%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{selink}{HTML}{1A5E7A}
\definecolor{selfill}{HTML}{EAF3F7}
\definecolor{nemink}{HTML}{0E6B58}
\definecolor{nemfill}{HTML}{E6F5F0}
\definecolor{nemcore}{HTML}{138A72}
\definecolor{rpink}{HTML}{8E4A1E}
\definecolor{rpfill}{HTML}{FDF2E9}
\definecolor{gateink}{HTML}{6C3483}
\definecolor{gatefill}{HTML}{F4ECF7}
\definecolor{outfill}{HTML}{EFECE6}

\newcommand{\papertitle}{Ground-State Quantum Spin-Nematic Order\\[0.14em]
  in the Square-Lattice Spin-\(1\) Bilinear--Biquadratic Model}
\newcommand{\pdfpapertitle}{Ground-State Quantum Spin-Nematic Order in the Square-Lattice Spin-1 Bilinear-Biquadratic Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 23, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Quantum spin-nematic long-range order and vanishing spin correlations in the square-lattice spin-1 bilinear-biquadratic model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.25\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{nemthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{nemrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{nemthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{nemrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.42\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.03}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.32\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\Id}{\mathbf 1}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\re}{\operatorname{Re}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\fnorm}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\btens}{b_{\mathrm{tensor}}}
\newcommand{\cI}{\mathcal I}

\newcommand{\cS}{\mathcal S}
\newcommand{\cE}{\mathcal E}
\newcommand{\TI}{\mathcal T}
\newcommand{\Min}{\mathcal M}
\newcommand{\Bulk}{\mathcal B}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\input{opening}
\input{model}
\input{thermodynamics}
\input{selection}
\input{infrared}
\input{certificates}
\input{discussion}
\appendix
\input{verification}

\input{references}
\end{document}

%% file: opening.tex
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{14.2pt}{18.4pt}\selectfont\papertitle\par}
  \vspace{0.55\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
A quantum spin nematic breaks continuous spin-rotation symmetry spontaneously through a rank-two quadrupolar tensor \(Q_i^{ab} = S_i^a S_i^b + S_i^b S_i^a - \frac{4}{3}\delta_{ab}\Id\) while retaining zero dipolar magnetic order at every wave vector. Although such ferroquadrupolar phases have long been predicted in isotropic two-dimensional spin-\(1\) magnets, previous rigorous proofs of quadrupolar long-range order were restricted to higher dimensions (\(d \ge 3\)), and establishing persistent quadrupolar order together with the decay of dipolar spin correlations in the same two-dimensional ground state has remained open. Here we prove ground-state quantum spin-nematic order in the single-layer square-lattice spin-\(1\) bilinear--biquadratic model \(H = \sum_{\langle i,j\rangle}[J\,\mathbf S_i \cdot \mathbf S_j - K\,(\mathbf S_i \cdot \mathbf S_j)^2]\) (\(K > 0\)), with no external field or spin anisotropy. Throughout the closed interval \(-1/2 \le J/K \le -979/2000\) (inside the ferroquadrupolar regime \(-1 < J/K < 0\)), every local limit of finite even-torus ground states is a translation-invariant energy-density minimizer on \(\Z^2\), and every state \(\omega\) in either class exhibits uniform quadrupolar long-range order alongside vanishing long-range spin correlations:
\[
  \btens(\omega) := \lim_{m\to\infty}\sum_{a,b=0}^{2}\omega\!\left[\left(\frac{1}{\abs{B_m}}\sum_{x\in B_m} Q_x^{ab}\right)^2\right] \ge \frac{1}{250} > 0,
  \qquad
  \lim_{\norm{x}\to\infty} \omega(S_0^a S_x^b) = 0,
\]
with the thermodynamic limit taken before sending the window size or separation to infinity. Across the entire open window \(-1 < J/K < 0\), we further show that distant spin expectations vanish with arbitrary local insertions (\(\lim_{x\to\infty}\omega(D S_x^a F) = 0\)) and that all distant single-site limits decompose into mixtures over the real symmetric uniaxial family \((1-p)\Id/3 + p\,nn^{\mathsf T}\) (\(0\le p\le 1\), \(\norm{n}=1\)), both on arbitrary connected bounded-degree infinite graphs and for all translation-invariant energy-density minimizers on \(\Z^2\). The proof combines a parity-preserving sign-structure and remote-conditioning analysis over \(-1 < J/K < 0\) with bond-centered reflection positivity, weak-measurement infrared bounds, and exact integer-certified finite inequalities over \(-1/2 \le J/K \le -979/2000\). All eight public theorems have been formally verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Isotropic magnets with spin \(S \ge 1\) admit higher-order exchange interactions beyond the Heisenberg bilinear coupling. The canonical microscopic Hamiltonian for \(S=1\) spins is the bilinear--biquadratic (BLBQ) model
\begin{equation}\label{eq:intro-H}
  H = \sum_{\langle i,j\rangle}\bigl[ J\,\mathbf S_i \cdot \mathbf S_j - K\,(\mathbf S_i \cdot \mathbf S_j)^2 \bigr],
\end{equation}
where each undirected nearest-neighbor bond \(\langle i,j\rangle\) is counted once. Early molecular-field studies distinguished dipolar and quadrupolar ordering~\cite{blume1969,chen1971,chen1973}. Matveev's spin-wave analysis~\cite{matveev1974} predicted a uniform quadrupolar ground state for \(S=1\) and \(0<-J<K\). Andreev and Grishchuk~\cite{andreev1984} described the symmetry of spin nematics, and Papanicolaou~\cite{papanicolaou1986,papanicolaou1988} developed a semiclassical theory of the spin-\(1\) nematic. In a uniform uniaxial spin nematic, spin rotations are spontaneously broken by the symmetric traceless quadrupole tensor
\begin{equation}\label{eq:intro-Q}
  Q_i^{ab} = S_i^a S_i^b + S_i^b S_i^a - \frac{4}{3}\delta_{ab}\Id,
\end{equation}
which selects an unoriented axis (the director) \(\pm n\). The phase preserves time reversal and has no dipolar order at any wave vector~\cite{penc2011}. Near the ferromagnetic boundary, Ivanov and Kolezhuk~\cite{ivanov2003} derived a nonlinear sigma model with target space \(\mathbb{RP}^2\) reflecting \(n\sim -n\).

On the square lattice, the product-state phase diagram~\cite{toth2012} places this ferroquadrupolar phase in the interval \(K>0\), \(-1<J/K<0\). Writing \((J,-K)=r(\cos\theta,\sin\theta)\) with \(r>0\), we move from the \(SU(3)\) ferromagnet at \(\theta=5\pi/4\) to the purely biquadratic model with bipartite \(SU(3)\) symmetry at \(\theta=3\pi/2\) as \(J/K\) increases. In the convention \(H=-\sum_{\langle i,j\rangle}[J_1\mathbf S_i\cdot\mathbf S_j+J_2(\mathbf S_i\cdot\mathbf S_j)^2]\), the interval is \(0<J_1<J_2\), with \(J_1=-J\) and \(J_2=K\). Microscopic sources of biquadratic exchange include spin-one bosons in optical lattices~\cite{imambekov2003} and fourth-order exchange processes in Mott insulators~\cite{tanaka2018}.

In square-lattice quantum Monte Carlo simulations, Harada and Kawashima found no evidence of uniform or staggered magnetization in this interval~\cite{harada2001}. They subsequently identified a nonzero uniform quadrupole moment~\cite{harada2002}. A valence-bond mean-field treatment~\cite{zhang2005} and tensor-network simulations~\cite{niesen2017} also support ferroquadrupolar order throughout \(-1<J/K<0\). At positive temperature in two dimensions, the Mermin--Wagner theorem~\cite{mermin1966} and its extension to general equilibrium states~\cite{fp1981} preclude spontaneous breaking of spin-rotation symmetry. Chubukov~\cite{chubukov1990} formulated a Mermin--Wagner-type argument and analyzed fluctuation effects in spin nematics.

A ground-state proof faces two difficulties. First, one must control the contribution of nonzero momenta to the quadrupolar structure factor. Infrared bounds~\cite{fss1976,dls1978} have long been effective for ground-state order in two-dimensional antiferromagnets at sufficiently large spin~\cite{np1986}. For the spin-\(1\) BLBQ model, Tanaka, Tanaka, and Idogaki~\cite{tti2001} proved uniform quadrupolar order at zero temperature in \(d=3\) for \(0<-2J\le K<-2.664J\). Their two-dimensional result concerns staggered dipolar order for antiferromagnetic bilinear exchange. At sufficiently low positive temperatures, Ueltschi~\cite{ueltschi2013} proved quadrupolar order in \(d\ge 5\) for \(0\le -J\le K/2\) and noted that \(d\ge 3\) suffices near \(J/K=-1/2\). Betz, Klippel, and Nauth~\cite{bkn2026} sharpened the underlying random-loop connectivity bounds in \(d\ge 3\) by optimizing over combinations of short-distance correlations. Lees~\cite{lees2014} proved quadrupolar order for small antiferromagnetic \(J>0\) in \(d\ge 6\).

For our square-lattice problem, the unweighted infrared estimate leaves no positive lower bound on the zero mode. Kennedy, Lieb, and Shastry~\cite{kls1988} reduced the question of N\'eel order for the two-dimensional spin-\(1/2\) antiferromagnet to inequalities on short-distance correlations. Chadha et al.~\cite{chadha2026} combined a generalization of these inequalities with the quantum many-body bootstrap on the square lattice. We apply this strategy to the rank-two tensor, deriving the infrared estimate directly for all translation-invariant energy-density minimizers.

Second, even a fully polarized spin-\(1\) product state has quadrupolar order, with \(\langle Q_i^{zz}\rangle=2/3\) for polarization along \(z\). For \(0<-J<K\), Tanaka and Idogaki~\cite{tanaka1997} proved that the ground state on any connected finite lattice of even size is a singlet. Singletness still permits staggered order. To exclude dipolar Bragg peaks at every wave vector we prove decay of spin correlations in the same state that exhibits quadrupolar order.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.10,12.42) {(a) Certified ground-state structure along the coupling ratio \(J/K\) (\(K > 0\))};

\begin{scope}
  \clip (0.10,8.85) rectangle (15.70,10.45);

  \fill[outfill] (0.10,8.85) rectangle (2.70,10.45);
  \fill[outfill] (13.10,8.85) rectangle (15.70,10.45);

  \fill[selfill] (2.70,8.85) rectangle (13.10,10.45);

  \begin{scope}
    \clip (8.04,8.85) rectangle (13.10,10.45);
    \foreach \xh in {6.2,6.56,...,13.4} {
      \draw[selink!22,line width=0.38pt] (\xh,8.80) -- ++(1.8,1.8);
    }
  \end{scope}

  \fill[nemcore] (7.90,8.85) rectangle (8.04,10.45);

  \draw[subgray!85,line width=0.95pt] (2.70,8.85) -- (2.70,10.45);
  \draw[rpink!85,densely dashed,line width=0.85pt] (7.90,8.85) -- (7.90,10.45);
  \draw[subgray!85,line width=0.95pt] (13.10,8.85) -- (13.10,10.45);

  \node[font=\fontsize{6.4pt}{7.6pt}\selectfont,text=subgray,align=center] at (1.40,9.65)
    {\(J/K < -1\)\\[-0.5pt]\textit{(outside scope)}};
  \node[font=\fontsize{6.4pt}{7.6pt}\selectfont,text=subgray,align=center] at (14.40,9.65)
    {\(J/K > 0\)\\[-0.5pt]\textit{(outside scope)}};

  \node[font=\fontsize{6.1pt}{7.4pt}\selectfont,text=selink,align=center] at (5.30,9.65)
    {\textbf{Dipole vanishing \& uniaxiality}\\[-0.2pt]
     \(\omega(D S_x^a F)\to 0,\; R = \frac{1-p}{3}\Id + p\,nn^{\mathsf T}\)\\[-0.2pt]
     \textit{(connected graphs \& all \(\Z^2\) minimizers)}};

  \node[font=\fontsize{6.1pt}{7.4pt}\selectfont,text=selink,align=center,
        fill=white,fill opacity=0.92,text opacity=1,inner sep=2.2pt,rounded corners=1.2pt]
    at (10.58,9.65)
    {\textbf{Selection + IR bound proved}\\[-0.2pt]
     \(\btens > 0\) \textit{not established here}};
\end{scope}

\draw[subgray!75,line width=0.65pt] (0.10,8.85) rectangle (15.70,10.45);

\draw[rpink!85,line width=0.7pt] (7.94,10.58) -- (7.94,10.68) -- (13.06,10.68) -- (13.06,10.58);
\node[above=1pt,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=rpink] at (10.50,10.68)
  {Reflection positivity \& IR bound (\(-1/2 \le J/K \le 0\), Sec.~\ref{sec:infrared})};

\draw[selink!85,line width=0.75pt] (2.74,11.30) -- (2.74,11.42) -- (13.06,11.42) -- (13.06,11.30);
\node[above=1pt,font=\scriptsize\bfseries,text=selink] at (7.90,11.42)
  {Open window \(-1 < J/K < 0\) (\(\theta \in (5\pi/4,\,3\pi/2)\)): Thms.~\ref{thm:periodic-bragg}(1) \&~\ref{thm:selection}};

\foreach \xv/\xl in {2.70/{-1}, 13.10/{0}} {
  \draw[subgray!85,line width=0.7pt] (\xv,8.85) -- (\xv,8.73);
  \node[below=1pt,font=\scriptsize] at (\xv,8.73) {\(\xl\)};
}
\draw[subgray!85,line width=0.7pt] (7.90,8.85) -- (7.90,8.73);
\node[anchor=north east,font=\scriptsize,inner sep=1.5pt] at (7.86,8.72) {\(-1/2\)};

\node[font=\fontsize{6.2pt}{7.2pt}\selectfont,text=subgray] at (2.70,8.16) {\(SU(3)\) FM};
\node[font=\fontsize{6.2pt}{7.2pt}\selectfont,text=subgray] at (13.10,8.16) {Biquadratic};

\draw[nemink,line width=0.95pt,->] (7.97,8.85) -- (7.97,7.80);
\node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=nemink] at (8.08,8.32)
  {\([-1/2,\,-979/2000]\)};

\fill[nemfill] (0.10,6.32) rectangle (15.70,7.78);
\draw[nemink,line width=1.0pt,rounded corners=2pt] (0.10,6.32) rectangle (15.70,7.78);

\node[anchor=north west,font=\scriptsize\bfseries,text=nemink] at (0.30,7.66)
  {Certified Quantum Spin-Nematic Phase on \(\Z^2\) (Theorem~\ref{thm:nematic}, \code{quantum_nematic})};
\node[anchor=north west,font=\fontsize{6.6pt}{8.6pt}\selectfont,text=subgray,align=left,text width=14.9cm] at (0.30,7.25)
  {Across \(-1/2 \le J/K \le -979/2000\) (\(\eta = 1+2J/K \in [0,\,21/1000]\)), every even periodic bulk limit \(\omega \in \Bulk(J,K)\) and every TI density minimizer \(\omega \in \Min(J,K)\) obeys
   \textbf{\textcolor{nemink}{\(\btens(\omega) \ge 1/250 > 0\)}} \emph{and}
   \textbf{\textcolor{selink}{\(\lim_{x\to\infty}\omega(D S_x^a F) = 0\)}} in the \textbf{same state}.};

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.10,5.96) {(b) Uniaxial remote-state geometry};

\begin{scope}
  \clip (0.10,0.25) rectangle (7.65,5.55);
  \fill[white] (0.10,0.25) rectangle (7.65,5.55);

  \begin{scope}[shift={(1.88,3.62)}]
    \draw[subgray!40,line width=0.55pt,->] (-1.30,0) -- (1.30,0);
    \draw[subgray!40,line width=0.55pt,->] (0,-1.18) -- (0,1.25);

    \begin{scope}[rotate=-28]
      \fill[nemcore,fill opacity=0.16] (0,0) ellipse (1.02 and 0.38);
      \draw[nemink,line width=0.85pt] (0,0) ellipse (1.02 and 0.38);
      \draw[nemink!55,densely dashed,line width=0.55pt] (-1.02,0) -- (1.02,0);
      \draw[nemink!85,line width=0.65pt,->] (0.16,0.03) -- (0.82,0.11);
      \draw[nemink!85,line width=0.65pt,->] (-0.16,-0.03) -- (-0.82,-0.11);
    \end{scope}

    \draw[linknavy,line width=1.40pt,<->] (-0.50,-0.96) -- (0.50,0.96);
    \fill[linknavy] (0,0) circle (1.8pt);

    \node[font=\scriptsize\bfseries,text=linknavy,anchor=west] at (0.52,0.96) {\(+n\)};
    \node[font=\scriptsize\bfseries,text=linknavy,anchor=east] at (-0.52,-0.96) {\(-n\)};
    \node[font=\fontsize{6.0pt}{7.0pt}\selectfont,text=nemink,align=center] at (0.0,-1.48)
      {Equatorial fluctuations \(\perp n\)};
  \end{scope}

  \begin{scope}[shift={(5.58,3.62)}]
    \draw[subgray!65,line width=0.6pt,->] (-1.42,-0.92) -- (1.52,-0.92);
    \draw[subgray!65,line width=0.6pt,->] (-1.32,-0.98) -- (-1.32,1.18);
    \node[font=\fontsize{6.2pt}{7pt}\selectfont,text=subgray,anchor=south] at (-1.32,1.20) {eval.};

    \draw[subgray!45,densely dotted,line width=0.6pt] (-1.32,-0.30) -- (1.42,-0.30);
    \node[font=\fontsize{6.0pt}{7pt}\selectfont,text=subgray,anchor=east] at (-1.35,-0.30) {\(\tfrac{1}{3}\)};

    \fill[selink!35] (-1.02,-0.92) rectangle (-0.40,-0.64);
    \draw[selink,line width=0.7pt] (-1.02,-0.92) rectangle (-0.40,-0.64);

    \fill[selink!35] (-0.22,-0.92) rectangle (0.40,-0.64);
    \draw[selink,line width=0.7pt] (-0.22,-0.92) rectangle (0.40,-0.64);

    \fill[nemcore!55] (0.58,-0.92) rectangle (1.20,0.40);
    \draw[nemink,line width=0.7pt] (0.58,-0.92) rectangle (1.20,0.40);

    \draw[selink,line width=0.6pt] (-0.96,-0.53) -- (-0.96,-0.45) -- (0.34,-0.45) -- (0.34,-0.53);
    \node[font=\fontsize{6.0pt}{7pt}\selectfont,text=selink,above=1pt] at (-0.31,-0.45)
      {equal: \(\tfrac{1-p}{3}\)};

    \node[font=\fontsize{6.0pt}{7pt}\selectfont,text=nemink,above=1pt] at (0.89,0.42)
      {\(\tfrac{1+2p}{3}\)};

    \node[font=\fontsize{6.0pt}{7pt}\selectfont,text=subgray,below=1pt] at (-0.71,-0.93) {\(v_1\)};
    \node[font=\fontsize{6.0pt}{7pt}\selectfont,text=subgray,below=1pt] at (0.09,-0.93) {\(v_2\)};
    \node[font=\fontsize{6.0pt}{7pt}\selectfont,text=subgray,below=1pt] at (0.89,-0.93) {\(v_3\)};

    \node[font=\fontsize{6.0pt}{7.0pt}\selectfont,text=linknavy,align=center] at (0.08,-1.48)
      {\(3\)-site sign rules out \(v_1 < v_2 < v_3\)};
  \end{scope}

  \draw[subgray!30,line width=0.45pt] (0.28,1.76) -- (7.45,1.76);
  \node[font=\fontsize{6.2pt}{8.2pt}\selectfont,text=subgray,align=left,anchor=north west]
    at (0.28,1.66)
    {Remote matrix \(R = \frac{1-p}{3}\Id + p\,nn^{\mathsf T}\) (\(0\le p\le 1\), \(\norm{n}=1\)):\\
     \(\bullet\) Real symmetric \(\implies \Tr(R S^a) = 0\) (no dipolar order).\\
     \(\bullet\) \(\Tr(R Q^{ab}) = -2p(n_a n_b - \frac{1}{3}\delta_{ab})\); selection allows \(p = 0\).};
\end{scope}
\draw[subgray!70,line width=0.65pt] (0.10,0.25) rectangle (7.65,5.55);

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (8.15,5.96) {(c) Two-track proof architecture};

\begin{scope}
  \clip (8.15,0.25) rectangle (15.70,5.55);
  \fill[white] (8.15,0.25) rectangle (15.70,5.55);

  \node[draw=selink,fill=selfill,rounded corners=2pt,line width=0.75pt,
        text width=3.26cm,align=center,font=\fontsize{6.0pt}{7.1pt}\selectfont,inner sep=2.2pt]
    (s1) at (10.02,5.02)
    {\textbf{\textcolor{selink}{Track 1: Sign Structure}}\\[-0.2pt]\(-1 < J/K < 0\)};

  \node[draw=selink!65,fill=white,rounded corners=1.5pt,line width=0.55pt,
        text width=3.26cm,align=center,font=\fontsize{5.9pt}{7.0pt}\selectfont,inner sep=2.2pt]
    (s2) at (10.02,3.88)
    {Positive rates \(-J,\,K+J>0\)\\
     Path alignment (Sec.~\ref{sec:selection})\\
     \(2\)- \& \(3\)-site sign inequalities};

  \node[draw=selink!65,fill=white,rounded corners=1.5pt,line width=0.55pt,
        text width=3.26cm,align=center,font=\fontsize{5.9pt}{7.0pt}\selectfont,inner sep=2.2pt]
    (s3) at (10.02,2.56)
    {Remote conditioning \&\\
     Krein--Milman factorization\\
     \(\implies\) \code{NoDipole}, \code{Uniaxial}};

  \node[draw=rpink,fill=rpfill,rounded corners=2pt,line width=0.75pt,
        text width=3.26cm,align=center,font=\fontsize{6.0pt}{7.1pt}\selectfont,inner sep=2.2pt]
    (r1) at (13.82,5.02)
    {\textbf{\textcolor{rpink}{Track 2: IR + Bootstrap}}\\[-0.2pt]\(-1/2 \le J/K \le -979/2000\)};

  \node[draw=rpink!65,fill=white,rounded corners=1.5pt,line width=0.55pt,
        text width=3.26cm,align=center,font=\fontsize{5.9pt}{7.0pt}\selectfont,inner sep=2.2pt]
    (r2) at (13.82,3.88)
    {Bond-centered RP \& weak\\
     measurements (Sec.~\ref{sec:infrared})\\
     \(\implies\) affine budget \(B(u,w)\)};

  \node[draw=rpink!65,fill=white,rounded corners=1.5pt,line width=0.55pt,
        text width=3.26cm,align=center,font=\fontsize{5.9pt}{7.0pt}\selectfont,inner sep=2.2pt]
    (r3) at (13.82,2.56)
    {Width-\(3\) strip, \(2\) commutators,\\
     \(5\) Gram patches (Sec.~\ref{sec:certificates})\\
     \(\implies \btens(\omega) \ge 1/250\)};

  \node[draw=nemink,fill=nemfill,rounded corners=2pt,line width=0.95pt,
        text width=6.92cm,align=center,font=\fontsize{6.1pt}{7.6pt}\selectfont,inner sep=3.0pt]
    (both) at (11.92,1.02)
    {\textbf{\textcolor{nemink}{Theorem~\ref{thm:nematic}: Coexistence in the Same State \(\omega\)}}\\
     Even periodic bulk limits \(\subseteq\) TI minimizers (Thm.~\ref{thm:periodic-bragg})\\
     \(\btens(\omega) \ge 1/250 > 0\) \;and\; \(\omega(D S_x^a F) \to 0\) simultaneously};

  \draw[selink,line width=0.7pt,->] (s1.south) -- (s2.north);
  \draw[selink,line width=0.7pt,->] (s2.south) -- (s3.north);
  \draw[rpink,line width=0.7pt,->] (r1.south) -- (r2.north);
  \draw[rpink,line width=0.7pt,->] (r2.south) -- (r3.north);
  \draw[nemink,line width=0.8pt,->] (s3.south) -- (s3.south |- both.north);
  \draw[nemink,line width=0.8pt,->] (r3.south) -- (r3.south |- both.north);
\end{scope}
\draw[subgray!70,line width=0.65pt] (8.15,0.25) rectangle (15.70,5.55);
\end{tikzpicture}
\caption{Summary of the certified results for the spin-\(1\) bilinear--biquadratic model \(H = \sum_{\langle i,j\rangle}[J\,\mathbf S_i\cdot\mathbf S_j - K(\mathbf S_i\cdot\mathbf S_j)^2]\) (\(K > 0\)). (a) Across the open ferroquadrupolar interval \(-1 < J/K < 0\), distant dipolar expectations vanish and distant single-site matrix units are constrained to mixtures of real symmetric uniaxial matrices; across \(-1/2 \le J/K \le 0\), bond-centered reflection positivity yields a thermodynamic infrared bound; and across the closed interval \(-1/2 \le J/K \le -979/2000\), uniform quadrupolar long-range order \(\btens \ge 1/250\) coexists with vanishing spin correlations in the same state. (b) Physical interpretation of the uniaxial remote matrix \(R = (1-p)\Id/3 + p\,nn^{\mathsf T}\): for a uniaxial component with \(p > 0\), spins fluctuate predominantly in the equatorial plane orthogonal to the headless director \(\pm n\), while the three-site cyclic sign inequality rules out three distinct eigenvalues. (c) Architecture of the two independent proof tracks that merge in Theorem~\ref{thm:nematic}.}
\label{fig:overview}
\end{figure}

In this paper, we resolve both difficulties on the single-layer square lattice and prove the coexistence of uniform quadrupolar long-range order and vanishing spin correlations in the same infinite-volume zero-temperature state. Figure~\ref{fig:overview} summarizes our certified phase diagram, uniaxial remote-state geometry, and proof architecture. Our main results organize into three layers:
\begin{enumerate}
  \item \emph{Thermodynamic ground states and Bragg intensity (Section~\ref{sec:thermo}).} After confirming exact Cartesian spin-\(1\) identities and existence of finite-volume and thermodynamic states for all \(J,K\in\R\), we prove that for \(K > 0\) and \(-1 < J/K < 0\), every local limit of even periodic square-lattice ground states (including arbitrary mixtures of finite-volume ground states, without assuming ground-state uniqueness) is automatically translation-invariant and minimizes the energy density. Independently of the couplings, for every translation-invariant state \(\omega\) on \(\Z^2\), the tensor Bragg weight \(\btens(\omega)\), defined as the infimum of the nine-component quadrupole window average over all nonempty finite windows, is nonnegative and equals the limit of square-window averages as the side length grows.
  \item \emph{Dipole vanishing and uniaxial selection across \(-1 < J/K < 0\) (Section~\ref{sec:selection}).} Throughout the entire open window \(K > 0\), \(-1 < J/K < 0\), every finite-volume ground-state limit on an arbitrary connected infinite graph of uniformly bounded degree satisfies \(\lim_{x\to\infty}\omega(D S_x^a F) = 0\) for all local operators \(D,F\) and all spin components \(a\) (where \(x\to\infty\) along the cofinite filter). Moreover, every weak cluster point of distant single-site matrix units is central on local tests and has a nonempty joint approximate spectrum contained in the uniaxial real symmetric family \((1-p)\Id/3 + p\,nn^{\mathsf T}\) (\(0\le p\le 1\), \(\norm{n}=1\)). Using positive-density disjoint packing and conditioning by dominated positive maps, we prove the exact same selection theorem for every translation-invariant energy-density minimizer on \(\Z^2\), without assuming that the state arises as a limit of finite-volume ground states.
  \item \emph{Coexistence of quadrupolar order and vanishing spin correlations on \(-1/2 \le J/K \le -979/2000\) (Sections~\ref{sec:infrared}--\ref{sec:certificates}).} Combining bond-centered reflection positivity on even tori with rational weak local measurements, we derive a thermodynamic first-moment infrared bound valid for every translation-invariant energy-density minimizer across \(-1/2 \le J/K \le 0\). We isolate the zero-momentum Bragg weight via a sign-changing Fourier test polynomial \(W\) majorized by a certified sum-of-squares polynomial \(R\), evaluate its Brillouin-zone budget via exact rotated one-dimensional random walks, obtain an explicit affine lower bound on the bond gain from a width-\(3\) finitely correlated strip state with a completely positive reset term and orthogonal two-site seam gates, and combine two local stationarity commutator identities with \(32\) integer Gram certificates across five \(6\)- and \(9\)-site patches. Exact rational interpolation across the closed interval \(-1/2 \le J/K \le -979/2000\) yields \(\btens(\omega) \ge 1/250 > 0\) simultaneously with dipole vanishing in the same state \(\omega\), for both even periodic ground-state limits and all translation-invariant energy-density minimizers.
\end{enumerate}

The eight public results (Proposition~\ref{prop:model-existence} and Theorems~\ref{thm:periodic-bragg}--\ref{thm:nematic}) and the finite certificates used in their Lean proofs have been formally verified from first principles in Lean~4.36.0~\cite{lean4,mathlib}; the standalone formalization is publicly available at \url{https://github.com/takkyu2/spin1-nematic-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25564888}, and Appendix~\ref{app:verification} records the exact correspondence between the statements here and the eight comparison targets checked independently by Lean's default kernel and \code{con-ron}. Section~\ref{sec:discussion} discusses physical implications, scope boundaries, and open problems.

%% file: model.tex
\section{Model and Main Results}\label{sec:model}

We work in units with lattice spacing \(1\) and \(\hbar = 1\). All definitions in this section match the independent formal specification in \code{Challenge.lean} (Appendix~\ref{app:verification}).

\subsection{Cartesian spin-\(1\) algebra and finite-volume Hamiltonians}

Each site carries the local Hilbert space \(\C^3\) with orthonormal basis \(\{\lvert a\rangle : a \in C\}\), where \(C = \mathrm{Fin}\,3 = \{0,1,2\}\) is indexed cyclically modulo \(3\). Let \(\mathrm{Ind} = C \times C\) and let \(\mathrm{Mat} = M_3(\C)\). The Cartesian spin-\(1\) generators are
\begin{equation}\label{eq:spin-def}
  (S^a)_{bc} = -\ii\,\varepsilon_{abc},
  \qquad\text{i.e.}\qquad
  S^a = \ii\,E_{a+2,\,a+1} - \ii\,E_{a+1,\,a+2} \quad (a \in C),
\end{equation}
where \(E_{ab} = \lvert a\rangle\langle b\rvert \in \mathrm{Mat}\) denotes the elementary matrix unit. The symmetric traceless quadrupole tensor components are
\begin{equation}\label{eq:quad-def}
  Q^{ab} = S^a S^b + S^b S^a - \frac{4}{3}\delta_{ab}\Id
  \qquad (a,b \in C).
\end{equation}

For a finite vertex set \(X\), the configuration space is \(\mathrm{Config}(X) = C^X\), the many-body Hilbert space is \(\C^{\mathrm{Config}(X)} \cong (\C^3)^{\otimes \abs{X}}\), and \(\mathrm{Op}(X)\) denotes linear operators (matrices) on \(\C^{\mathrm{Config}(X)}\). For a site \(x \in X\) and \(i = (a,b) \in \mathrm{Ind}\), let \(E_i(x) = E_{ab}(x) \in \mathrm{Op}(X)\) act as \(\lvert a\rangle\langle b\rvert\) on site \(x\) and as the identity on \(X \setminus \{x\}\). For a single-site matrix \(A \in \mathrm{Mat}\), we write \(A_x = \sum_{a,b} A_{ab} E_{ab}(x)\). A \emph{word} on a (finite or infinite) vertex set \(V\) is a finite ordered list \(w = [(x_1,i_1),\dots,(x_k,i_k)] \in \mathrm{Word}(V) = \mathrm{List}(V \times \mathrm{Ind})\), which on a finite set \(X\) represents the ordered operator product \(O(w) = E_{i_1}(x_1)\cdots E_{i_k}(x_k)\) (with \(O([]) = \Id\)). Given any map \(f : X \to Y\) and \(w \in \mathrm{Word}(X)\), the relabeled word is \(f_* w = [(f(x_1),i_1),\dots,(f(x_k),i_k)]\).

A \emph{moment table} on \(V\) is a function \(\omega : \mathrm{Word}(V) \to \C\). For a wave function \(\psi \in \C^{\mathrm{Config}(X)}\) with squared norm \(\norm{\psi}^2 = \sum_\sigma \abs{\psi(\sigma)}^2 = 1\), its pure moment table is \(\omega_\psi(w) = \langle \psi, O(w)\psi\rangle\). On a finite set \(X\), let \(\cE(X) \subset \C^{\mathrm{Word}(X)}\) denote the closed convex hull (in the product topology over \(\R\)) of all pure moment tables \(\omega_\psi\) with \(\norm{\psi}^2 = 1\). Equivalently, \(\cE(X)\) is the set of expectation functionals of all density matrices on \((\C^3)^{\otimes\abs{X}}\). For an arbitrary vertex set \(V\), a moment table \(\omega : \mathrm{Word}(V) \to \C\) is a \emph{local state}, written \(\mathrm{Local}(\omega)\), if for every finite type \(X\) and every injection \(f : X \hookrightarrow V\), the pulled-back table \(w \mapsto \omega(f_* w)\) belongs to \(\cE(X)\). Because every restriction is taken from the same table \(\omega\), moments automatically agree on overlapping finite regions.

A finite simple bond set \(E \subset X \times X\) chooses one orientation per undirected edge, meaning that \((x,y)\in E\) implies \(x \ne y\) and \((y,x) \notin E\). For real couplings \(J, K \in \R\), the finite-volume BLBQ Hamiltonian with no additive energy shift is
\begin{equation}\label{eq:ham-def}
  H_E(J,K) = \sum_{(x,y)\in E} \bigl[ J\,\mathbf S_x \cdot \mathbf S_y - K\,(\mathbf S_x \cdot \mathbf S_y)^2 \bigr],
  \qquad \mathbf S_x \cdot \mathbf S_y = \sum_{a \in C} S_x^a S_y^a.
\end{equation}
Define the two-site swap and pair operators on distinct sites \(x,y\) by
\begin{equation}\label{eq:TP-def}
  T_{xy} = \sum_{a,b\in C} E_{ab}(x) E_{ba}(y),
  \qquad
  P_{xy} = \sum_{a,b\in C} E_{ab}(x) E_{ab}(y),
\end{equation}
so that \(T_{xy}^2 = \Id\), \(T_{xy} P_{xy} = P_{xy} T_{xy} = P_{xy}\), and \(P_{xy}^2 = 3 P_{xy}\) (in bra--ket notation, \(P_{xy} = \lvert\Omega\rangle\langle\Omega\rvert_{xy}\) where \(\lvert\Omega\rangle = \sum_{a\in C}\lvert aa\rangle\) is the unnormalized \(SO(3)\)-invariant singlet). For any table \(m\) on \(X\), define the \emph{bond gain} (minus the bond energy) and total \emph{score} by
\begin{align}
  g_{J,K}(m;x,y) &= K\,\re m([]) - J\sum_{a,b\in C}\re m([(x,a,b),(y,b,a)]) \nonumber\\
  &\quad + (K+J)\sum_{a,b\in C}\re m([(x,a,b),(y,a,b)]), \label{eq:gain-def}\\
  \mathrm{score}_{J,K}(E;m) &= \sum_{(x,y)\in E} g_{J,K}(m;x,y). \label{eq:score-def}
\end{align}
A finite-volume state \(m \in \cE(X)\) is a \emph{ground state} on \(E\), written \(\mathrm{Ground}_{J,K}(E;m)\), if \(\mathrm{score}_{J,K}(E;n) \le \mathrm{score}_{J,K}(E;m)\) for all \(n \in \cE(X)\). Notice that mixed ground states are explicitly permitted.

\subsection{Infinite-volume states and order parameters}

Let \(V\) be an infinite vertex set and \(G\) a simple graph on \(V\). A \emph{finite box} for \(V\) is a tuple \(B = (X, p, E)\) consisting of a finite vertex set \(X\), a labeling map \(p : V \to X\), and a bond set \(E \subset X \times X\). A sequence of boxes \((B_n)_{n\in\Nat}\) \emph{locally approximates} \(G\) if:
\begin{enumerate}
  \item \(E_n\) is simple for every \(n\);
  \item for all \(x,y\in V\), eventually \(p_n(x) = p_n(y) \implies x = y\);
  \item for every edge \(xy\) of \(G\), eventually \((p_n(x),p_n(y)) \in E_n\) or \((p_n(y),p_n(x)) \in E_n\);
  \item there exists \(d \in \Nat\) such that for every \(x\in V\), eventually the degree of \(p_n(x)\) in \(E_n\) is at most \(d\) (counting any extra finite-box edges).
\end{enumerate}
A table \(\omega\) on \(V\) is a \emph{ground-state limit} along \((B_n)\), written \(\mathrm{Limit}_{J,K}(B;\omega)\), if there exist ground states \(m_n\) satisfying \(\mathrm{Ground}_{J,K}(E_n;m_n)\) for all \(n\) such that \(\lim_{n\to\infty} m_n((p_n)_* w) = \omega(w)\) for every word \(w \in \mathrm{Word}(V)\).

Specializing to the square lattice \(\Z^2\), let \(e_0 = (1,0)\) and \(e_1 = (0,1)\). For \(L \in \Nat\), let \(\Lambda_L = (\Z/(L+3)\Z)^2\) be the periodic square torus of side length \(m_L = L + 3 \ge 3\), equipped with projection \(p_L : \Z^2 \to \Lambda_L\) and bond set
\[
  E_L = \bigl\{ (x,\, x + p_L(e_a)) : x \in \Lambda_L,\; a \in \{0,1\} \bigr\}.
\]
The set \(\Bulk(J,K)\) of \emph{even periodic bulk limits} consists of all tables \(\omega\) on \(\Z^2\) arising as \(\mathrm{Limit}_{J,K}((\Lambda_{L_n});\omega)\) along some diverging sequence \(L_n \to \infty\) with \(L_n + 3\) even (that is, side lengths \(4, 6, 8, \dots\)). The set \(\TI\) of \emph{translation-invariant states} on \(\Z^2\) consists of all local states \(\omega\) satisfying \(\omega((x+\cdot)_* w) = \omega(w)\) for all \(x \in \Z^2\) and \(w \in \mathrm{Word}(\Z^2)\). For \(\omega \in \TI\), the energy density per site is
\begin{equation}\label{eq:energy-density}
  e_{J,K}(\omega) = -\sum_{a\in\{0,1\}} g_{J,K}(\omega; 0, e_a),
\end{equation}
and the set \(\Min(J,K)\) of \emph{translation-invariant energy-density minimizers} consists of all \(\omega \in \TI\) such that \(e_{J,K}(\omega) \le e_{J,K}(\eta)\) for every \(\eta \in \TI\).

For any two-site expectation of matrices \(A, B \in \mathrm{Mat}\), we abbreviate
\[
  \omega(A_x B_y) = \sum_{i,j\in\mathrm{Ind}} A_i B_j\,\omega([(x,i),(y,j)]).
\]
On \(\Z^2\), the contracted quadrupole two-point kernel, window average over a nonempty finite set \(F \subset \Z^2\), and tensor Bragg intensity are defined by
\begin{align}
  \tau_\omega(x,y) &= \sum_{a,b\in C} \re\,\omega(Q_x^{ab} Q_y^{ab}), \qquad
  I_\omega(F) = \frac{1}{\abs{F}^2}\sum_{x,y\in F} \tau_\omega(x,y), \label{eq:window-def}\\
  \btens(\omega) &= \inf\bigl\{ I_\omega(F) : F \subset \Z^2 \text{ finite and nonempty} \bigr\}. \label{eq:bragg-def}
\end{align}
All nine ordered pairs \((a,b)\in C^2\) are summed, with no one-point subtraction. For \(L\in\Nat\), let \(B_{L+3} = \{0,\dots,L+2\}^2 \subset \Z^2\).

\subsection{Remote limits and uniaxiality}

To characterize distant spin and quadrupolar observables in arbitrary infinite-volume states (including mixed states), let \(V\) be an infinite set and let \(\mathcal F_{\mathrm{cof}}\) denote the cofinite filter on \(V\) (whose neighborhoods are complements of finite sets). Convergence to \(0\) along \(\mathcal F_{\mathrm{cof}}\) means that for every \(\varepsilon > 0\) the bound holds for all \(x \in V\) outside a finite set, so it implies vanishing along every sequence leaving finite sets and, for translation-invariant lattice states, excludes dipolar Bragg weight at every wave vector \(k\).

A \emph{local matrix polynomial} is a finite linear combination \(D = \sum_\alpha c_\alpha w_\alpha\) of words on \(V\). For two local polynomials \(D, F\) and \(A \in \mathrm{Mat}\), we write \(\omega(D A_x F)\) for the bilinear expansion \(\sum_{\alpha,\beta} c_\alpha d_\beta \sum_{i\in\mathrm{Ind}} A_i\,\omega(w_\alpha \mathbin{\Vert} [(x,i)] \mathbin{\Vert} v_\beta)\), where \(\Vert\) denotes word concatenation. We say that \(\omega\) satisfies \emph{two-sided dipole vanishing}, denoted \(\mathrm{NoDipole}(\omega)\), if
\begin{equation}\label{eq:nodipole}
  \lim_{x \to \mathcal F_{\mathrm{cof}}} \omega(D S_x^a F) = 0
  \qquad\text{for all local polynomials } D, F \text{ and all } a \in C.
\end{equation}

Let \(U\) be any free ultrafilter on \(V\) (meaning \(U \le \mathcal F_{\mathrm{cof}}\), i.e.\ every cofinite set belongs to \(U\)). For a local state \(\omega\), define its \emph{iterated remote limit} \(M = \mathrm{remote}_U(\omega) : \mathrm{Word}(V) \times \mathrm{List}(\mathrm{Ind}) \to \C\) recursively by
\begin{equation}\label{eq:remote-def}
  M(w, []) = \omega(w),
  \qquad
  M(w,\, i :: l) = \lim_{x \to U} M\bigl(w \mathbin{\Vert} [(x,i)],\, l\bigr).
\end{equation}
Thus the remote indices in \(l\) are sent to infinity sequentially from right to left along the same ultrafilter \(U\). For \(p \in [0,1]\) and a real unit vector \(n \in \R^3\) (\(\sum_{a\in C} n_a^2 = 1\)), define the real symmetric uniaxial matrix
\begin{equation}\label{eq:axis-def}
  R_{p,n} = \frac{1-p}{3}\,\Id + p\,n n^{\mathsf T} \in \mathrm{Mat}.
\end{equation}
Note that \(R_{p,-n} = R_{p,n}\) and that the isotropic matrix \(\Id/3\) corresponds to \(p = 0\). A joint table \(M : \mathrm{Word}(V) \times \mathrm{List}(\mathrm{Ind}) \to \C\) is \emph{uniaxial}, written \(\mathrm{Uniaxial}(M)\), if \(M\) lies in the closed convex hull (over \(\R\) in the product topology) of all product tables of the form
\[
  N(w, l) = \eta(w) \prod_{i \in l} (R_{p,n})_i,
  \qquad \mathrm{Local}(\eta),\quad p \in [0,1],\quad \norm{n} = 1,
\]
with a single common matrix \(R_{p,n}\) across every remote factor in \(l\).

To probe the remote algebra with normalized local state vectors, for any finite \(X\), injection \(f : X \hookrightarrow V\), and operator \(D \in \mathrm{Op}(X)\), define the tested remote moment functional \(z_{M,f,D} : \mathrm{List}(\mathrm{Ind}) \to \C\) by expanding \(D^\dagger D\) in the local word slot:
\[
  z_{M,f,D}(l) = \sum_{\sigma,\tau\in\mathrm{Config}(X)} (D^\dagger D)_{\sigma\tau}\, M\bigl(f_* w_{\sigma\tau},\, l\bigr),
\]
where \(w_{\sigma\tau} = \prod_{x\in X} E_{\sigma(x),\tau(x)}(x)\). For a candidate nine-entry array \(r : \mathrm{Ind} \to \C\), define the nine-component squared residual (using \(i^* = (b,a)\) for \(i=(a,b)\), corresponding to \(E_{ab}^\dagger = E_{ba}\)) by
\begin{equation}\label{eq:residual-def}
  \mathrm{res}(z, r) = \sum_{i\in\mathrm{Ind}} \re\Bigl( z([i^*, i]) - \overline{r_i}\,z([i]) - r_i\,z([i^*]) + \abs{r_i}^2 z([]) \Bigr).
\end{equation}
We call \(r\) a \emph{joint approximate eigenvalue} of \(M\) if for every \(\varepsilon > 0\) there exist finite \(X\), \(f : X \hookrightarrow V\), and \(D \in \mathrm{Op}(X)\) such that \(z_{M,f,D}([]) = 1\) and \(\mathrm{res}(z_{M,f,D}, r) < \varepsilon\). We write \(\mathrm{AxialSpectrum}(M)\) for the statement that the set of joint approximate eigenvalues of \(M\) is nonempty and every joint approximate eigenvalue has the uniaxial form \(r = R_{p,n}\) for some \(p\in[0,1]\) and \(\norm{n}=1\).

Finally, considering the two-sided remote map \(x \mapsto \bigl((w,i,v) \mapsto \omega(w \mathbin{\Vert} [(x,i)] \mathbin{\Vert} v)\bigr)\), we say that \(\omega\) satisfies \(\mathrm{WeakAxes}(\omega)\) if this map has at least one cluster point \(R\) along \(\mathcal F_{\mathrm{cof}}\), and for every such cluster point \(R\): (i) there exists a free ultrafilter \(U \le \mathcal F_{\mathrm{cof}}\) such that \(\mathrm{Uniaxial}(\mathrm{remote}_U(\omega))\), \(\mathrm{AxialSpectrum}(\mathrm{remote}_U(\omega))\), and \(R(w,i,v) = \mathrm{remote}_U(\omega)(w\mathbin{\Vert} v, [i])\); and (ii) if \(R\) acts as a scalar, \(R(w,i,v) = \omega(w\mathbin{\Vert} v)\,r_i\) for all \(w,i,v\), then \(r = R_{p,n}\) for some \(p\in[0,1]\) and \(\norm{n}=1\).

\subsection{Order of limits and main theorems}

\paragraph{Order of limits.}
In every finite-volume limit result below, an exact zero-temperature ground state (pure or mixed) is chosen in each finite box first; a single subsequence converging on every fixed local word is then extracted as the box grows; and only with this infinite-volume state held fixed do we take the large-window quadrupole limit \(L \to \infty\) or the large-distance limit \(x \to \mathcal F_{\mathrm{cof}}\). For states assumed directly to lie in \(\Min(J,K)\), convergence from finite-volume ground states is never assumed.

\begin{proposition}[Model faithfulness and nonvacuity]\label{prop:model-existence}
The following hold:
\begin{enumerate}
  \item \emph{Exact algebra and torus geometry (\code{model_faithfulness}).} The generators~\eqref{eq:spin-def} satisfy \((S^a)^\dagger = S^a\), \(\sum_{a\in C}(S^a)^2 = 2\,\Id\), \(S^a S^b = \delta_{ab}\Id - E_{ba}\), and \(Q^{ab} = \frac{2}{3}\delta_{ab}\Id - E_{ab} - E_{ba}\). For every \(L\in\Nat\), the periodic torus \(E_L\) is simple with \(2(L+3)^2\) bonds, \(\abs{B_{L+3}} = (L+3)^2\), and every site has degree at most \(4\). For every finite simple bond set \(E\) and all \(J,K\in\R\), \(H_E(J,K)\) is Hermitian and \(\mathrm{score}_{J,K}(E;\omega_\psi) = -\re\langle \psi, H_E(J,K)\psi\rangle\) for every wave function \(\psi\).
  \item \emph{Existence (\code{nonvacuity}).} For all \(J,K\in\R\): every finite bond set \(E\) admits a normalized pure ground state; every sequence of boxes on a countable vertex set admits a strictly increasing subsequence with a ground-state limit; and both \(\Bulk(J,K)\) and \(\Min(J,K)\) are nonempty.
  \item \emph{General bounded-degree exhaustions (\code{graph_nonvacuity}).} For every connected infinite simple graph \(G\) of uniformly bounded degree and all \(J,K\in\R\), there exist a locally approximating sequence of finite boxes \((B_n)\) and a local state \(\omega\) satisfying \(\mathrm{Limit}_{J,K}(B;\omega)\).
\end{enumerate}
\end{proposition}

\begin{theorem}[Periodic bulk minimizers and tensor Bragg intensity]\label{thm:periodic-bragg}
\leavevmode
\begin{enumerate}
  \item \emph{Translation invariance and minimization (\code{periodic}).} Let \(K > 0\) and \(-1 < J/K < 0\). Then every even periodic ground-state limit is a translation-invariant energy-density minimizer: \(\Bulk(J,K) \subseteq \Min(J,K)\).
  \item \emph{Square-window convergence (\code{bragg_intensity}).} For every translation-invariant state \(\omega \in \TI\) on \(\Z^2\) (independently of couplings),
  \[
    0 \le \btens(\omega) \le I_\omega(F) \quad (\text{for every nonempty finite } F \subset \Z^2),
    \qquad
    \lim_{L\to\infty} I_\omega(B_{L+3}) = \btens(\omega).
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Dipole vanishing and uniaxial selection on \(-1 < J/K < 0\)]\label{thm:selection}
Let \(K > 0\) and \(-1 < J/K < 0\).
\begin{enumerate}
  \item \emph{Arbitrary connected infinite graphs (\code{graph_selection}).} Let \(G\) be a connected infinite simple graph on \(V\), let \((B_n)\) locally approximate \(G\), and let \(\omega\) satisfy \(\mathrm{Limit}_{J,K}(B;\omega)\). Then \(\mathrm{Local}(\omega)\), \(\mathrm{WeakAxes}(\omega)\), and \(\mathrm{NoDipole}(\omega)\) hold; in particular, \(\lim_{y\to\mathcal F_{\mathrm{cof}}} \omega(S_x^a S_y^b) = 0\) for all \(x\in V\) and \(a,b\in C\). Moreover, for every free ultrafilter \(U \le \mathcal F_{\mathrm{cof}}\), \(\mathrm{remote}_U(\omega)\) satisfies \(\mathrm{Uniaxial}\), \(\mathrm{AxialSpectrum}\), and two-sided centrality:
  \[
    \lim_{x \to U} \mathrm{remote}_U(\omega)\bigl(w \mathbin{\Vert} [(x,i)] \mathbin{\Vert} v,\, l\bigr)
    = \mathrm{remote}_U(\omega)\bigl(w \mathbin{\Vert} v,\, i :: l\bigr)
  \]
  for all \(w,v\in\mathrm{Word}(V)\), \(i\in\mathrm{Ind}\), and \(l\in\mathrm{List}(\mathrm{Ind})\).
  \item \emph{Square-lattice density minimizers (\code{density_selection}).} For every \(\omega \in \Bulk(J,K) \cup \Min(J,K)\) on \(\Z^2\), \(\mathrm{NoDipole}(\omega)\), \(\lim_{y\to\mathcal F_{\mathrm{cof}}}\omega(S_x^a S_y^b) = 0\) (for all \(x\in\Z^2\), \(a,b\in C\)), and \(\mathrm{WeakAxes}(\omega)\) hold, and for every free ultrafilter \(U \le \mathcal F_{\mathrm{cof}}\) on \(\Z^2\), \(\mathrm{remote}_U(\omega)\) satisfies \(\mathrm{Uniaxial}\) and \(\mathrm{AxialSpectrum}\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Zero-temperature quantum spin-nematic order on \(\Z^2\)]\label{thm:nematic}
Let \(K > 0\) and \(-1/2 \le J/K \le -979/2000\). Then both \(\Bulk(J,K)\) and \(\Min(J,K)\) are nonempty, and every state \(\omega \in \Bulk(J,K) \cup \Min(J,K)\) satisfies \(\omega \in \Min(J,K)\) together with
\begin{equation}\label{eq:main-coexistence}
  \btens(\omega) \ge \frac{1}{250} > 0,
  \qquad
  \lim_{L\to\infty} I_\omega(B_{L+3}) = \btens(\omega),
  \qquad
  \mathrm{NoDipole}(\omega),
\end{equation}
and in particular \(\lim_{x\to\mathcal F_{\mathrm{cof}}} \omega(S_0^a S_x^b) = 0\) for all \(a,b \in C\), simultaneously in the same state \(\omega\).
\end{theorem}

%% file: thermodynamics.tex
\section{Periodic Ground States and Bragg Weight}\label{sec:thermo}

In this section we prove Proposition~\ref{prop:model-existence} and Theorem~\ref{thm:periodic-bragg}.

\subsection{Finite-volume ground states and local limits}

Direct computation in the \(3\times 3\) Cartesian basis~\eqref{eq:spin-def} gives \((S^a)^\dagger = S^a\) and \(S^a S^b = \delta_{ab}\Id - E_{ba}\). Summing \(a=b\) yields \(\sum_{a\in C}(S^a)^2 = 3\Id - \sum_a E_{aa} = 2\Id\), confirming spin \(S = 1\), and symmetrizing gives \(Q^{ab} = \frac{2}{3}\delta_{ab}\Id - E_{ab} - E_{ba}\).

For two distinct sites \(x \ne y\), single-site operators on \(x\) and \(y\) commute. Expanding \(\mathbf S_x\cdot\mathbf S_y = \sum_a S_x^a S_y^a\) directly from~\eqref{eq:spin-def} gives
\begin{equation}\label{eq:bond-identities}
  \mathbf S_x \cdot \mathbf S_y = T_{xy} - P_{xy},
  \qquad
  (\mathbf S_x \cdot \mathbf S_y)^2 = \Id + P_{xy}.
\end{equation}
Indeed, for the square,
\[
  (\mathbf S_x\cdot\mathbf S_y)^2
  = \sum_{a,b} (S^a S^b)_x (S^a S^b)_y
  = \sum_a (\Id - E_{aa}(x))(\Id - E_{aa}(y)) + \sum_{a\ne b} E_{ba}(x) E_{ba}(y)
  = \Id + P_{xy},
\]
using \(\sum_a E_{aa} = \Id\). In this basis \(P_{xy}\) is three times the spin-singlet projector~\cite{kaul2012}. The swap and pair terms below are the two operators in the spin-\(1\) random-loop representation~\cite{ueltschi2013}, with normalized weights \(-J/K\) and \(1+J/K\) for \(0<-J<K\). For all \(J,K\in\R\) and any simple bond set \(E\), \(H_E(J,K)\) is Hermitian and
\begin{equation}\label{eq:neg-bond}
  -\bigl[J\,\mathbf S_x\cdot\mathbf S_y - K(\mathbf S_x\cdot\mathbf S_y)^2\bigr]
  = K\,\Id - J\,T_{xy} + (K+J)\,P_{xy},
\end{equation}
so \(\mathrm{score}_{J,K}(E;\omega_\psi) = -\re\langle\psi, H_E(J,K)\psi\rangle\). On the torus \(\Lambda_L\) of side \(m_L = L+3 \ge 3\), every coordinate satisfies \(1 \ne 0\) and \(1 + 1 \ne 0\) in \(\Z/m_L\Z\), so \(E_L\) has no self-loops or antiparallel pairs; the map \((x,a) \mapsto (x, x + p_L(e_a))\) is injective, giving \(\abs{E_L} = 2 m_L^2\), \(\abs{B_{m_L}} = m_L^2\), and degree bound \(4\) at every site. This proves Proposition~\ref{prop:model-existence}(1).

Every finite-volume matrix \(D \in \mathrm{Op}(X)\) expands in matrix-unit words as
\[
  D = \sum_{\sigma,\tau\in\mathrm{Config}(X)} D_{\sigma\tau} \prod_{x\in X} E_{\sigma(x),\tau(x)}(x).
\]
Furthermore, every element \(m \in \cE(X)\) admits a finite-family representation \(m(w) = \sum_\alpha \langle \psi_\alpha, O(w)\psi_\alpha\rangle\) with \(\sum_\alpha \norm{\psi_\alpha}^2 = 1\) (by Carath\'eodory's theorem on the compact finite-dimensional image of the unit sphere). Since the unit sphere in \(\C^{\mathrm{Config}(X)}\) is compact and \(\psi \mapsto \mathrm{score}_{J,K}(E;\omega_\psi)\) is continuous, the maximum over pure states is attained by a normalized vector \(\psi_0\); by convexity and continuity, \(\omega_{\psi_0}\) maximizes \(\mathrm{score}_{J,K}(E;\cdot)\) over all of \(\cE(X)\). For a simple bond set \(E\), in any ground state \(m\) with finite-family representation \((\psi_\alpha)\), the nonnegative Hermitian operator
\begin{equation}\label{eq:gap-op}
  \Delta_E(m) = H_E(J,K) + \mathrm{score}_{J,K}(E;m)\,\Id \succeq 0
\end{equation}
satisfies \(\sum_\alpha \langle\psi_\alpha, \Delta_E(m)\psi_\alpha\rangle = 0\), whence \(\Delta_E(m)\psi_\alpha = 0\) for every \(\alpha\).

For any moment table \(m \in \cE(X)\) and any word \(w\), Cauchy--Schwarz yields \(\abs{m(w)} \le 1\). If \(V\) is countable, then \(\mathrm{Word}(V)\) is countable and the product of closed unit disks \(\mathbb D^{\mathrm{Word}(V)}\) is compact and metrizable. Hence every sequence of finite-box ground states along \((B_n)\) admits a strictly increasing subsequence converging on all words, giving \(\mathrm{Limit}_{J,K}(B\circ u;\omega)\). Taking \(L_n = 2n + 1\) (even side lengths \(2n+4\)) yields \(\Bulk(J,K) \ne \emptyset\).

To construct an element of \(\Min(J,K)\) for arbitrary \(J,K\in\R\), we introduce the torus translation average
\[
  \overline m_L(w) = \frac{1}{m_L^2}\sum_{x\in\Lambda_L} m\bigl((x + p_L(\cdot))_* w\bigr)
\]
of any state \(m \in \cE(\Lambda_L)\). Each \(\overline m_L\) is a translation-invariant moment table on \(\Z^2\) (with \(p_L\) eventually injective on every finite support, so any local limit of \(\overline m_L\) as \(L \to \infty\) is automatically a local state in \(\TI\)), and its energy density equals \(e_{J,K}(\overline m_L) = -\mathrm{score}_{J,K}(E_L;m)/m_L^2\). Let \(B_{J,K} = \abs{K} + 9(\abs{J} + \abs{K+J})\), so that \(\abs{g_{J,K}(\eta;x,y)} \le B_{J,K}\) for every local state \(\eta\). For any competitor \(\eta \in \TI\), lifting \(\Lambda_L\) to \(B_{m_L} \subset \Z^2\) agrees with the \(\Z^2\) bonds except on the \(2m_L\) wrap-around seam edges, where each bond differs by at most \(2 B_{J,K}\). Therefore, for any torus ground state \(m_L\) on \(\Lambda_L\),
\begin{equation}\label{eq:seam-comparison}
  e_{J,K}(\overline m_L)
  \le e_{J,K}(\eta) + \frac{4 B_{J,K}}{m_L}.
\end{equation}
Extracting a locally convergent subsequence of \((\overline m_L)\) produces a state \(\omega \in \TI\) satisfying \(e_{J,K}(\omega) \le e_{J,K}(\eta)\) for all \(\eta \in \TI\), so \(\Min(J,K) \ne \emptyset\). Applying the same subsequence extraction and~\eqref{eq:seam-comparison} to any subsequence of \(P_L(J,K)\) shows that every cluster point equals \(P(J,K)\), establishing
\begin{equation}\label{eq:box-pressure}
  P_L(J,K) = \sup_{m\in\cE(\Lambda_L)} \frac{\mathrm{score}_{J,K}(E_L;m)}{m_L^2}
  \;\xrightarrow{\;L\to\infty\;}\;
  P(J,K) = \sup_{\eta\in\TI}\bigl(-e_{J,K}(\eta)\bigr) = -e_{J,K}(\omega)
\end{equation}
for every \(\omega \in \Min(J,K)\).

Finally, for Proposition~\ref{prop:model-existence}(3), let \(G\) be a connected infinite simple graph on \(V\) with uniform degree bound \(d\). Connectivity and finite degrees imply that \(V\) is countable, so there is a bijection \(e : V \simeq \Nat\). Defining \(B_n\) on \(X_n = \{0,\dots,n\}\) with \(p_n(x) = \min(e(x),n)\) and induced oriented edges \(\{(a,b) : a < b,\; G\text{-adj}(e^{-1}(a),e^{-1}(b))\}\) gives a simple approximating sequence of degree at most \(d\). Extracting a locally convergent ground-state subsequence yields \(\omega\) satisfying \(\mathrm{Limit}_{J,K}(B\circ u;\omega)\), and eventual injectivity of \(p_{u(n)}\) on every finite subset ensures \(\mathrm{Local}(\omega)\). This completes Proposition~\ref{prop:model-existence}.

\subsection{Translation invariance of periodic ground states}

We now prove Theorem~\ref{thm:periodic-bragg}(1). Assume \(K > 0\) and \(-1 < J/K < 0\), so that the off-diagonal transition rates \(-J > 0\) and \(K + J > 0\) in~\eqref{eq:neg-bond} are both strictly positive.

\begin{lemma}[Zero propagation and translation invariance on finite tori]\label{lem:perron-ti}
Let \(K > 0\), \(-1 < J/K < 0\), and \(L \in \Nat\). Every ground state \(m \in \cE(\Lambda_L)\) on the periodic torus \(\Lambda_L\) (pure or mixed) is translation-invariant: \(m((u+\cdot)_* w) = m(w)\) for all \(u \in \Lambda_L\) and \(w \in \mathrm{Word}(\Lambda_L)\).
\end{lemma}

\begin{proof}
Let \(m\) be a ground state on \(\Lambda_L\) with gap operator \(\Delta_L = \Delta_{E_L}(m) \succeq 0\) and finite-family representation \((\psi_\alpha)\), so \(\Delta_L \psi_\alpha = 0\) for every \(\alpha\). It suffices to show that every ground vector \(\psi\) with \(\Delta_L \psi = 0\) obeys \(\tau_u \psi = \psi\) for all \(u \in \Lambda_L\), where \((\tau_u\psi)(\sigma) = \psi(\sigma \circ (u+\cdot))\).

First, let \(\abs{\psi}(\sigma) = \abs{\psi(\sigma)}\) be the entrywise modulus. Because every bond term in~\eqref{eq:neg-bond} has nonnegative matrix elements \(-J > 0\) and \(K + J > 0\) in the configuration basis, \(\mathrm{score}_{J,K}(E_L;\omega_\psi) \le \mathrm{score}_{J,K}(E_L;\omega_{\abs{\psi}})\), while \(\norm{\abs{\psi}}^2 = \norm{\psi}^2\). Hence \(\langle \abs{\psi}, \Delta_L \abs{\psi}\rangle \le \langle \psi, \Delta_L \psi\rangle = 0\), and positivity of \(\Delta_L\) forces \(\Delta_L \abs{\psi} = 0\).

Second, suppose \(\varphi\) satisfies \(\Delta_L \varphi = 0\) and \(\varphi(\sigma) = 0\) at some configuration \(\sigma\). Evaluating the real part of \((\Delta_L \abs{\varphi})(\sigma) = 0\) and using \(\abs{\varphi}(\sigma) = 0\) together with~\eqref{eq:neg-bond} gives
\[
  \sum_{(x,y)\in E_L} \Bigl[ (-J)\,\abs{\varphi(\sigma \circ (x\;y))} + (K+J)\,\re\bigl((P_{xy}\abs{\varphi})(\sigma)\bigr) \Bigr] = 0.
\]
Every summand is nonnegative because \((P_{xy}\abs{\varphi})(\sigma) = \delta_{\sigma(x),\sigma(y)}\sum_c \abs{\varphi(\sigma_{x,y\mapsto c})} \ge 0\). Since \(-J > 0\), every nearest-neighbor swap \((x\;y)\) satisfies \(\varphi(\sigma \circ (x\;y)) = 0\). On the connected torus \(\Lambda_L\), nearest-neighbor transpositions generate the entire symmetric group \(\mathrm{Sym}(\Lambda_L)\), and in particular every lattice translation \(x \mapsto u + x\). Hence \(\varphi(\sigma) = 0\) implies \(\varphi(\sigma \circ (u+\cdot)) = 0\) for every \(u \in \Lambda_L\).

Third, given any ground vector \(\psi\), set \(v = \sum_{u\in\Lambda_L} \tau_u\abs{\psi}\). By translation invariance of \(H_{E_L}(J,K)\), \(\Delta_L v = 0\), and whenever \(\psi(\sigma) \ne 0\) we have \(v(\sigma) \ge \abs{\psi(\sigma)} > 0\). For any fixed \(\sigma\) with \(\psi(\sigma) \ne 0\), the ground vector \(\varphi = v(\sigma)\psi - \psi(\sigma)v\) vanishes at \(\sigma\), hence vanishes at \(\sigma \circ (u+\cdot)\) for every \(u\in\Lambda_L\). Since \(v\) is translation-invariant and \(v(\sigma) \ne 0\), this yields \(\psi(\sigma \circ (u+\cdot)) = \psi(\sigma)\); if \(\psi(\sigma) = 0\), zero propagation already gives \(\psi(\sigma \circ (u+\cdot)) = 0\). Thus \(\tau_u\psi = \psi\) for every ground vector \(\psi\), and therefore every mixed ground state \(m\) is translation-invariant.
\end{proof}

Notice that Lemma~\ref{lem:perron-ti} does \emph{not} assume ground-state uniqueness on \(\Lambda_L\) (nor does it require even side length). For any \(\omega \in \Bulk(J,K)\) with approximating ground states \(m_n\) on \(\Lambda_{L_n}\), Lemma~\ref{lem:perron-ti} implies \(\overline{m_n}(w) = m_n((p_{L_n})_* w)\) identically for every \(n\) and every word \(w\), so~\eqref{eq:seam-comparison} passes directly to the limit and proves \(\omega \in \Min(J,K)\), establishing Theorem~\ref{thm:periodic-bragg}(1).

\subsection{Square-window convergence of the tensor Bragg weight}

We now prove Theorem~\ref{thm:periodic-bragg}(2). Let \(\omega \in \TI\) be any translation-invariant state on \(\Z^2\). For any nonempty finite index sets \(I, J\) and maps \(f : I \to \Z^2\), \(g : J \to \Z^2\), define the real bilinear average
\[
  C_\omega(f,g) = \frac{1}{\abs{I}\abs{J}}\sum_{i\in I}\sum_{j\in J} \tau_\omega(f(i), g(j)).
\]
Because each \(Q^{ab}\) is Hermitian, for any finite restriction of \(\omega\) and any real scalars \(c,d\) we have \(\sum_{a,b}\omega\bigl((c\sum_i Q_{f(i)}^{ab} - d\sum_j Q_{g(j)}^{ab})^2\bigr) \ge 0\). Setting \(c = \abs{I}^{-1}, d = 0\) gives nonnegativity \(I_\omega(F) = C_\omega(F,F) \ge 0\) (hence \(0 \le \btens(\omega) \le I_\omega(F)\) for every nonempty finite \(F\)), while setting \(c = \abs{I}^{-1}, d = \abs{J}^{-1}\) yields the polarization inequality
\[
  2\,C_\omega(F, G) \le I_\omega(F) + I_\omega(G).
\]
Fix any nonempty finite window \(F \subset \Z^2\). Averaging this inequality over all shifts \(z \in B_{m_L}\) and using translation invariance \(I_\omega(z + F) = I_\omega(F)\) gives
\begin{equation}\label{eq:bragg-polar}
  \frac{2}{m_L^2}\sum_{z\in B_{m_L}} C_\omega(B_{m_L},\, z + F)
  \le I_\omega(B_{m_L}) + I_\omega(F).
\end{equation}
On the other hand, writing \(t(x) = \tau_\omega(0, x)\) (which is uniformly bounded by \(\abs{t(x)} \le M_Q\)) and letting \(\mathrm{samp}_L(f) = m_L^{-4}\sum_{x,y\in B_{m_L}} f(y-x)\), translation invariance rewrites the average on the left of~\eqref{eq:bragg-polar} as
\[
  \frac{1}{m_L^2}\sum_{z\in B_{m_L}} C_\omega(B_{m_L},\, z + F)
  = \frac{1}{\abs{F}}\sum_{u\in F} \mathrm{samp}_L\bigl(x \mapsto t(x+u)\bigr),
\]
whereas \(I_\omega(B_{m_L}) = \mathrm{samp}_L(t)\). Shifting by one lattice step \(e_a\) alters at most \(m_L\) boundary sites in \(B_{m_L}\), so \(\abs{\mathrm{samp}_L(t(\cdot + e_a)) - \mathrm{samp}_L(t)} \le 2 M_Q / m_L \to 0\); by induction on integer steps, \(\mathrm{samp}_L(t(\cdot + u)) - \mathrm{samp}_L(t) \to 0\) for every fixed \(u \in \Z^2\). Combining this with~\eqref{eq:bragg-polar} yields \(\limsup_{L\to\infty} I_\omega(B_{m_L}) \le I_\omega(F)\) for every nonempty finite \(F \subset \Z^2\), and taking the infimum over \(F\) gives \(\lim_{L\to\infty} I_\omega(B_{m_L}) = \btens(\omega)\), proving Theorem~\ref{thm:periodic-bragg}(2).

%% file: selection.tex
\section{Sign Structure and Uniaxial Selection}\label{sec:selection}

Throughout this section we assume \(K > 0\) and \(-1 < J/K < 0\), so both off-diagonal bond transition rates \(-J > 0\) and \(K + J > 0\) in~\eqref{eq:neg-bond} are strictly positive. We prove Theorem~\ref{thm:selection}(1) on arbitrary connected infinite graphs and then extend it to Theorem~\ref{thm:selection}(2) for all translation-invariant energy-density minimizers on \(\Z^2\).

\subsection{Configuration-law comparison and path alignment}

Let \(X\) be a finite vertex set with a simple bond set \(E\) and a normalized state \(m \in \cE(X)\), represented by a finite family \((\psi_\alpha)\). Write \(m_{\sigma\tau} = \sum_\alpha \overline{\psi_\alpha(\sigma)}\,\psi_\alpha(\tau) = m(\lvert\sigma\rangle\langle\tau\rvert)\) in the color basis \(\mathrm{Config}(X)\), with diagonal probability law \(p_\sigma = m_{\sigma\sigma} \ge 0\) (\(\sum_\sigma p_\sigma = 1\)). Define the geometric weight and phase discrepancy
\begin{equation}\label{eq:ab-def}
  a_{\sigma\tau} = \sqrt{p_\sigma p_\tau},
  \qquad
  b_{\sigma\tau} = 1 - \frac{\re m_{\sigma\tau}}{a_{\sigma\tau}}
  \quad (\text{with } b_{\sigma\tau} = 1 \text{ when } a_{\sigma\tau} = 0).
\end{equation}
Since \(\abs{\re m_{\sigma\tau}} \le a_{\sigma\tau}\) by Cauchy--Schwarz, we have \(0 \le b_{\sigma\tau} \le 2\) and \(a_{\sigma\tau} b_{\sigma\tau} = a_{\sigma\tau} - \re m_{\sigma\tau}\) identically (even when \(a_{\sigma\tau} = 0\), where \(m_{\sigma\tau} = 0\)). Moreover, expanding \(\sum_\alpha \abs{\psi_\alpha(\sigma)/\sqrt{p_\sigma} - 2\psi_\alpha(\tau)/\sqrt{p_\tau} + \psi_\alpha(\upsilon)/\sqrt{p_\upsilon}}^2 \ge 0\) when \(p_\sigma p_\tau p_\upsilon > 0\) (and using \(0 \le b \le 2\) directly when any of the three probabilities vanishes) yields the approximate triangle inequality
\begin{equation}\label{eq:dev-triangle}
  b_{\sigma\upsilon} \le 2\,(b_{\sigma\tau} + b_{\tau\upsilon})
  \qquad (\sigma,\tau,\upsilon \in \mathrm{Config}(X)).
\end{equation}

On any bond \(e = (x,y) \in E\), each elementary transition \(u\) in~\eqref{eq:neg-bond} either swaps colors \((a,b) \leftrightarrow (b,a)\) (at rate \(-J > 0\)) or updates an equal-color pair \((a,a) \leftrightarrow (b,b)\) (at rate \(K + J > 0\)), defining an involutive configuration permutation \(T_u \in \mathrm{Sym}(\mathrm{Config}(X))\). Let \(\mu(q)\) denote the pure nonnegative-amplitude state with wave function \(\sqrt{q(\sigma)}\), and let \(\mathrm{jump}_u(m)\) denote the one-way real expectation of the corresponding two-site transition operator on \(e\). Because \(-J, K + J > 0\), replacing \(m\) by \(\mu(p)\) cannot decrease the score on any bond; for any nontrivial move (\(T_u\sigma \ne \sigma\) on its active color pair), the phase defect obeys
\[
  \sum_\sigma a_{\sigma, T_u\sigma}\, b_{\sigma, T_u\sigma}
  = 2\bigl(\mathrm{jump}_{u}(\mu(p)) - \mathrm{jump}_{u}(m)\bigr),
\]
which is controlled by the total ground-energy excess \(e_{\mathrm{tot}} \ge \mathrm{score}_{J,K}(E; g) - \mathrm{score}_{J,K}(E; m)\).

To upgrade control from the geometric weight \(a_{\sigma, T_u\sigma}\) to the diagonal probability \(p_\sigma\) (handling configurations where \(p_{T_u\sigma} \ll p_\sigma\)), fix \(\varepsilon \in [0, 1]\) and form the blended law \(p_\varepsilon = (1-\varepsilon)p + \varepsilon(p \circ T_u)\) together with the trial state \(\mu(p_\varepsilon)\). By joint concavity of \(\sqrt{ab}\), every bond disjoint from \(\{x,y\}\) has nondecreasing transition expectation under \(p \mapsto p_\varepsilon\), while bonds incident to \(x\) or \(y\) lose at most \(O(\varepsilon)\) per incident bond. Specifically, if both \(x\) and \(y\) have degree at most \(d\) in \(E\) and \(r_u \in \{-J, K+J\}\) is the positive rate of \(u\), then
\begin{equation}\label{eq:control-bound}
  \mathrm{jump}_u(\mu(p_\varepsilon)) - \mathrm{jump}_u(m)
  \le c\,\varepsilon + e,
  \qquad
  e = \frac{e_{\mathrm{tot}}}{r_u},
\end{equation}
where \(c = 2d\bigl(\sum_v r_v\bigr)/r_u\) (summing over all \(18\) ordered bond transitions on an edge: \(9\) swaps and \(9\) pair updates) depends only on the couplings and the local degree bound \(d\). Taking \(\varepsilon = \delta^2\) with \(0 < \delta \le 1/2\), the elementary lower bound \(\frac{\delta}{2} p_\sigma \le \sqrt{p_{\delta^2}(\sigma)\,p_{\delta^2}(T_u\sigma)}\) together with \((1-\delta^2)a_{\sigma,T_u\sigma} \le \sqrt{p_{\delta^2}(\sigma)\,p_{\delta^2}(T_u\sigma)}\) yields the \emph{transfer inequality} for every bounded test \(k : \mathrm{Config}(X) \to [0, 2]\):
\begin{equation}\label{eq:walk-transfer}
  \frac{\delta}{2}\sum_\sigma p_\sigma k_\sigma
  \le \sum_\sigma a_{\sigma, T_u\sigma} k_\sigma + 4e + (4c + 2)\delta^2.
\end{equation}

Now consider a locally approximating sequence \((B_n)\) for a connected infinite graph \(G\) on \(V\), and a sequence of finite-volume states \((m_n)\) with vanishing \emph{total} ground-energy excess \(e_{\mathrm{tot}}(n) \to 0\) (called a \emph{near-ground sequence}, generalizing exact ground states where \(e_{\mathrm{tot}}(n) = 0\)). A sequence of configuration permutations \(T_n \in \mathrm{Sym}(\mathrm{Config}(X_n))\) is called a \emph{walk} if (i) for every bounded test sequence \(k_n \in [0,2]\) with \(\sum_\sigma p_n(\sigma) k_n(\sigma) \to 0\), also \(\sum_\sigma p_n(\sigma) k_n(T_n\sigma) \to 0\), and (ii) \(\sum_\sigma p_n(\sigma) b_{n;\,\sigma, T_n\sigma} \to 0\). Applying~\eqref{eq:walk-transfer} and sending \(n \to \infty\) before \(\delta \downarrow 0\) proves that every elementary bond move \(T_u\) on an edge of \(G\) is a walk. By~\eqref{eq:dev-triangle}, walks are closed under composition (\(T_n \circ U_n\)) and finite pointwise covers (if for each \(\sigma\), \(T_n\sigma = R_{i,n}\sigma\) for some \(i\) in a finite index set of walks \(R_i\)).

\begin{proposition}[Two-site and three-site sign inequalities]\label{prop:signs}
Let \(K > 0\), \(-1 < J/K < 0\), let \(G\) be a connected infinite simple graph on \(V\) locally approximated by \((B_n)\), and let \(\omega\) be a local limit of a near-ground sequence \((m_n)\) along \((B_n)\). Then \(\mathrm{Local}(\omega)\) holds, and in every common real orthogonal rotation of the Cartesian color basis \(\C^3\),
\begin{equation}\label{eq:two-three-signs}
  \re\,\omega\bigl(E_{ab}(x) E_{ab}(y)\bigr) \ge 0,
  \qquad
  \re\,\omega\bigl(E_{ab}(x) E_{bc}(y) E_{ca}(z)\bigr) \ge 0
\end{equation}
for all distinct sites \(x, y, z \in V\) and all colors \(a, b, c \in C\).
\end{proposition}

\begin{proof}
Since \(G\) is connected, any two vertices \(x, y \in V\) are joined by a finite path of edges in \(G\). Conjugating a nearest-neighbor swap along the path shows that the arbitrary two-site color swap \((x\;y)\) is a walk. Composing \((x\;y)\) with \((y\;z)\) produces a bijective walk whose action coincides with the cyclic operator \(E_{ab}(x) E_{bc}(y) E_{ca}(z)\) on its active configurations \((\sigma(x),\sigma(y),\sigma(z)) = (a,b,c)\) (while the operator vanishes on all other configurations). Likewise, picking a neighbor \(z\) of \(x\) in \(G\) and conjugating the pair-update move \((a,a)\leftrightarrow(b,b)\) on the bond \(xz\) by the swap \((y\;z)\) produces a walk realizing \(E_{ab}(x) E_{ab}(y)\) on its active configurations. Whenever an operator \(A_n\) agrees row-wise with a walk \(T_n\) on active rows and vanishes on inactive rows, we have
\[
  \re\,m_n(A_n) \ge -\sum_\sigma a_{n;\,\sigma, T_n\sigma}\, b_{n;\,\sigma, T_n\sigma}
  \ge -\sqrt{2\,\sum_\sigma p_n(\sigma)\, b_{n;\,\sigma, T_n\sigma}}
  \;\xrightarrow{\;n\to\infty\;}\; 0.
\]
Finally, the BLBQ Hamiltonian~\eqref{eq:ham-def} is invariant under common real orthogonal rotations \(O \in O(3)\) applied simultaneously to every site in the Cartesian basis (since \(T_{xy}\) and \(P_{xy}\) commute with \(O \otimes O\)), so~\eqref{eq:two-three-signs} holds in every rotated Cartesian basis.
\end{proof}

\subsection{Remote conditioning and extreme-point factorization}

Let \(U \le \mathcal F_{\mathrm{cof}}\) be a free ultrafilter on \(V\). For any local state \(\omega\), every word expectation lies in the compact unit disk \(\mathbb D\), so the recursive ultrafilter limit \(M = \mathrm{remote}_U(\omega)\) in~\eqref{eq:remote-def} exists at every depth \(l \in \mathrm{List}(\mathrm{Ind})\). Because any fixed local words \(w, v\) have finite support, a site \(x\) along \(U\) eventually avoids all sites of \(w\) and \(v\), so \(E_i(x)\) commutes with \(O(v)\), giving the two-sided centrality identity
\begin{equation}\label{eq:remote-central}
  \lim_{x \to U} \mathrm{remote}_U(\omega)\bigl(w \mathbin{\Vert} [(x,i)] \mathbin{\Vert} v,\, l\bigr)
  = \mathrm{remote}_U(\omega)\bigl(w \mathbin{\Vert} v,\, i :: l\bigr).
\end{equation}

Let \(\mathrm{low}\) denote the set of all local limits of near-ground sequences along all locally approximating sequences \((B_n)\) for \(G\), and let \(\cS = \overline{\mathrm{conv}}\{\mathrm{remote}_U(\eta) : \eta \in \mathrm{low}\}\) be the compact convex hull of their remote moment tables (every \(M \in \cS\) obeys \(\abs{M(w,l)} \le 1\)). For any single-site matrix \(A \in \mathrm{Mat}\), let \(T_A\) be the continuous linear map on joint tables appending \(A\) at the end of the remote list:
\[
  (T_A M)(w, l) = \sum_{i\in\mathrm{Ind}} A_i\, M(w,\, l \mathbin{\Vert} [i]).
\]
We say \(A \in \mathrm{Mat}\) is a \emph{Hermitian involution} (a mirror) if \(A^\dagger = A\) and \(A^2 = \Id\). For any Hermitian involution \(A\), real scalars \(c, d \in \R\), and nonempty finite set \(F \subset V\) of sites, consider the spatial average
\[
  B_F = c\,\Id + \frac{d}{\abs{F}}\sum_{x \in F} A_x.
\]
Let \(m_n \in \cE(X_n)\) be a state with total ground-energy excess at most \(e_n\) on \(B_n\), and assume \(p_n\) is injective on \(F\) with degree bound \(D\) at every \(p_n(x)\) (\(x \in F\)). If \(p_n(y)\) is neither equal to nor adjacent to \(p_n(x)\) in \(E_n\) (which excludes at most \(2D + 1\) sites \(y \in F\) for each \(x\)), then no single bond touches both \(p_n(x)\) and \(p_n(y)\), so the gap operator \(\Delta_n = \Delta_{E_n}(g_n) \succeq 0\) satisfies the algebraic cancellation identity
\[
  A_{p_n(x)} \Delta_n A_{p_n(y)} + A_{p_n(y)} \Delta_n A_{p_n(x)}
  = \Delta_n (A_{p_n(x)} A_{p_n(y)}) + (A_{p_n(x)} A_{p_n(y)}) \Delta_n.
\]
Combining this cancellation with Cauchy--Schwarz for the nonnegative real symmetric bilinear form \((P,Q)\mapsto \re m_n(P^\dagger \Delta_n Q)\) bounds the unnormalized energy excess of the filtered state \(m_n'(w) = m_n(B_F^\dagger O(w) B_F)\) by
\begin{equation}\label{eq:test-cost}
\begin{aligned}
  &\mathrm{score}_{J,K}(E_n; g_n)\,\re m_n'([]) - \mathrm{score}_{J,K}(E_n; m_n') \\
  &\qquad\le 2c^2 e_n + 2d^2\left[ \sqrt{e_n(e_n + 2C_D)} + \frac{(2D+1)(e_n + C_D)}{\abs{F}} \right],
\end{aligned}
\end{equation}
where \(C_D = 2 D B_{J,K}\) bounds the energy change of applying the unitary \(A_{p_n(x)}\) at a single site.

For each increasing finite set of local words, choosing large finite sets \(F \subset V\) of distinct sites outside their supports (from neighborhoods in \(U\)) approximates the one- and two-point remote limits of \((c\,\Id + d\,T_A)^2 M\) on empty remote lists \(l = []\) (with diagonal collisions \(x = y\) contributing \(O(1/\abs{F})\)). Extracting a diagonal local limit along sufficiently large boxes drives the right-hand side of~\eqref{eq:test-cost} to zero; uniqueness of the recursive remote limit~\eqref{eq:remote-def} then extends the identity to all remote lists \(l\), proving that the closed cone \(\R_{\ge 0}\,\cS\) is invariant under \((c\,\Id + d\,T_A)^2\) for every Hermitian involution \(A\) and all \(c,d\in\R\).

\begin{lemma}[Telescoping splitting and extreme-point factorization]\label{lem:factorization}
Let \(\cS\) be a compact convex set of normalized joint tables obeying the uniform bound \(\abs{M(w,l)} \le 1\), and assume that its closed cone \(\mathcal K = \R_{\ge 0}\,\cS\) is stable under \((c\,\Id + d\,T_A)^2\) for every Hermitian involution \(A\) and all \(c, d \in \R\). Then every extreme point \(M \in \mathrm{ext}(\cS)\) factorizes completely across all remote indices:
\begin{equation}\label{eq:extreme-factor}
  M(w, l) = M(w, []) \prod_{i \in l} R_i,
  \qquad
  R_i = M([], [i]).
\end{equation}
\end{lemma}

\begin{proof}
Fix a Hermitian involution \(A\) and choose \(d > 0\) small enough that \(d\sum_i \abs{A_i} < 1\), so that \(T = d\,T_A\) satisfies \(\abs{(T^{2n} M)(w,l)} \le (d\sum_i \abs{A_i})^{2n} \to 0\) coordinatewise as \(n \to \infty\). Cone stability under \((\Id \pm T)^2\) and \(T^2\) implies that for every \(P \in \mathcal K\), both \(T^2 P\) and
\[
  (\Id + T)^2(\Id - T)^2 P = (\Id - T^2)^2 P = P - 2 T^2 P + T^4 P
\]
belong to \(\mathcal K\). Summing \((\Id - T^2)^2 (T^{2k} M)\) over \(k = 0, \dots, n-1\) telescopes to
\[
  (\Id - T^2) M - (T^{2n} M - T^{2n+2} M) \in \mathcal K.
\]
Since \(\mathcal K\) is closed and \(T^{2n} M \to 0\), we obtain \((\Id - T^2) M \in \mathcal K\). Adding \((\Id \pm T)^2 M \in \mathcal K\) and dividing by \(2\) places both \(M + T M\) and \(M - T M\) in \(\mathcal K\). Because \(M\) is an extreme point of \(\cS\) and \(\abs{(TM)([],[])} < 1\), both \(M \pm T M\) must be nonnegative scalar multiples of \(M\), forcing \(T_A M = (T_A M)([],[])\,M\). Since Hermitian involutions span \(\mathrm{Mat}\) over \(\C\) (by the spectral theorem and \(P = \frac{1}{2}(\Id - (\Id - 2P))\) for every orthogonal projection \(P\)), linearity extends this identity to every matrix unit \(E_i\), and reverse induction on the length of \(l\) yields~\eqref{eq:extreme-factor}.
\end{proof}

\subsection{Uniaxial classification and dipole vanishing}

Let \(M \in \mathrm{ext}(\cS)\) be an extreme remote table, so \(M(w,l) = \eta(w)\prod_{i\in l} R_i\) with \(\eta(w) = M(w,[])\) and \(R \in \mathrm{Mat}\). Because every \(\eta' \in \mathrm{low}\) satisfies Proposition~\ref{prop:signs} and the sign inequalities are preserved by closed convex hulls and ultrafilter limits, the central matrix \(R\) is Hermitian, has \(\Tr(R) = 1\), and for every real orthogonal matrix \(O \in O(3)\) the rotated matrix \(\widetilde R = O R O^{\mathsf T}\) satisfies:
\begin{equation}\label{eq:oriented-matrix}
  \widetilde R_{aa} \ge 0,
  \qquad
  \re\bigl((\widetilde R_{ab})^2\bigr) \ge 0,
  \qquad
  \re\bigl(\widetilde R_{ab}\,\widetilde R_{bc}\,\widetilde R_{ca}\bigr) \ge 0
  \qquad (a,b,c \in C).
\end{equation}

\begin{lemma}[Uniaxial classification from two- and three-site signs]\label{lem:uniaxial-matrix}
Every Hermitian trace-one matrix \(R \in \mathrm{Mat}\) obeying~\eqref{eq:oriented-matrix} for all \(O \in O(3)\) has the real symmetric uniaxial form \(R = R_{p,n} = \frac{1-p}{3}\Id + p\,nn^{\mathsf T}\) for some \(p \in [0,1]\) and real unit vector \(n \in \R^3\).
\end{lemma}

\begin{proof}
Since \(R^\dagger = R\), its entrywise real part \(\re R\) is real symmetric and therefore diagonalized by some \(O_0 \in O(3)\): \(O_0 (\re R) O_0^{\mathsf T} = \diag(v_0, v_1, v_2)\). Set \(\widetilde R = O_0 R O_0^{\mathsf T}\). For \(a \ne b\), \(\widetilde R_{ab} = \ii y_{ab}\) is purely imaginary, so~\eqref{eq:oriented-matrix} gives \(0 \le \re(\widetilde R_{ab}^2) = -y_{ab}^2\), forcing \(y_{ab} = 0\). Hence \(\widetilde R = \diag(v_0, v_1, v_2)\) is real diagonal with \(v_a \ge 0\) and \(v_0 + v_1 + v_2 = 1\).

Next, let \(\{p, q, r\} = \{0, 1, 2\}\) be any permutation of the three axes such that \(v_p \ne v_r\), and fix \(s \in (0, 1)\). Set \(a = \sqrt{1-s}\), \(b = \sqrt{s}\), and \(t = 1/\sqrt{2}\), and define the \(3\times 3\) real orthogonal matrix \(O\) whose columns \(p, q, r\) are \((ta, ta, b)^{\mathsf T}\), \((t, -t, 0)^{\mathsf T}\), and \((tb, tb, -a)^{\mathsf T}\), respectively. Setting \(T = O\,\diag(v)\,O^{\mathsf T}\), direct computation yields
\[
  T_{01} = \frac{1}{2}\bigl((1-s)v_p + s v_r - v_q\bigr),
  \qquad
  T_{12} = T_{20} = t a b\,(v_p - v_r) \ne 0.
\]
The three-site cyclic sign condition \(T_{01} T_{12} T_{20} \ge 0\) cancels the positive square \((t a b(v_p - v_r))^2 > 0\) and gives \(v_q \le (1-s) v_p + s v_r\) for every \(s \in (0,1)\). Letting \(s \downarrow 0\) yields \(v_q \le v_p\). Applying this with \(p\) attaining \(\min_i v_i\) and \(r\) attaining \(\max_i v_i\) forces the third eigenvalue \(v_q\) to equal \(v_p\) whenever \(v_p \ne v_r\) (and trivially when \(v_p = v_r\)). Setting \(p_0 = v_r - v_p \in [0, 1]\) gives \(v_p = v_q = (1 - p_0)/3\) and \(v_r = (1 - p_0)/3 + p_0\), so \(R = O_0^{\mathsf T}\,\diag(v)\,O_0 = R_{p_0, n}\) where \(n\) is the \(r\)-th row of \(O_0\).
\end{proof}

By the Krein--Milman theorem on the compact convex set \(\cS\) (in the locally convex space of joint tables with the product topology), every \(M \in \cS\) lies in the closed convex hull of \(\mathrm{ext}(\cS)\), and hence \(\mathrm{Uniaxial}(\mathrm{remote}_U(\omega))\) holds for every \(\omega \in \mathrm{low}\) and every free ultrafilter \(U \le \mathcal F_{\mathrm{cof}}\).

From \(\mathrm{Uniaxial}(\mathrm{remote}_U(\omega))\) for all \(U \le \mathcal F_{\mathrm{cof}}\), the remaining conclusions of Theorem~\ref{thm:selection}(1) follow cleanly:
\begin{itemize}
  \item \emph{Dipole vanishing (\(\mathrm{NoDipole}\)).} Every uniaxial matrix \(R_{p,n}\) is real symmetric, whereas each spin generator \(S^a\) in~\eqref{eq:spin-def} is purely imaginary antisymmetric, so \(\sum_{i\in\mathrm{Ind}} (S^a)_i (R_{p,n})_i = \Tr(S^a R_{p,n}) = 0\). By linearity and continuity, \(\lim_{x\to U}\omega(w \mathbin{\Vert} [(x,i)] \mathbin{\Vert} v)\) contracted with \(S^a\) vanishes along every free ultrafilter \(U \le \mathcal F_{\mathrm{cof}}\). By the ultrafilter criterion for convergence along \(\mathcal F_{\mathrm{cof}}\), this upgrades automatically to full cofinite convergence \(\omega(D S_x^a F) \to 0\) for all local polynomials \(D, F\), and in particular \(\omega(S_x^a S_y^b) \to 0\).
  \item \emph{Weak cluster points (\(\mathrm{WeakAxes}\)).} Compactness of \(\mathbb D^{\mathrm{Word}(V)\times\mathrm{Ind}\times\mathrm{Word}(V)}\) yields at least one cluster point \(R\) of \(x \mapsto ((w,i,v) \mapsto \omega(w\mathbin{\Vert}[(x,i)]\mathbin{\Vert}v))\) along \(\mathcal F_{\mathrm{cof}}\). Each cluster point corresponds to a free ultrafilter \(U \le \mathcal F_{\mathrm{cof}}\), giving \(R(w,i,v) = \mathrm{remote}_U(\omega)(w\mathbin{\Vert} v, [i])\) by~\eqref{eq:remote-central}. If \(R(w,i,v) = \omega(w\mathbin{\Vert} v)\,r_i\) acts as a scalar, induction on \(l\) shows that \(\mathrm{remote}_U(\omega)\) already factorizes with matrix \(r\), and Lemma~\ref{lem:uniaxial-matrix} forces \(r = R_{p,n}\).
  \item \emph{Joint approximate spectrum (\(\mathrm{AxialSpectrum}\)).} On any uniaxial generator \(N(w,l) = \eta(w)\prod_{i\in l}(R_{p,n})_i\), evaluating the residual~\eqref{eq:residual-def} on the tested table \(z_{N,f,D}\) gives \(\mathrm{res}(z_{N,f,D}, r) = z_{N,f,D}([])\sum_{i\in\mathrm{Ind}}\abs{(R_{p,n})_i - r_i}^2\) with \(z_{N,f,D}([]) \ge 0\). If \(r\) lies outside the compact set \(\{R_{p,n}\}\), there is a uniform gap \(\delta > 0\) such that \(\sum_i \abs{(R_{p,n})_i - r_i}^2 \ge \delta\) for all \(p,n\); passing to the closed convex hull gives \(\mathrm{res}(z_{M,f,D}, r) \ge \delta\,z_{M,f,D}([]) = \delta\) for every normalized local probe, excluding \(r\) as an approximate eigenvalue. Conversely, to prove existence of at least one joint approximate eigenvalue, let \(\mathcal P\) be the compact convex hull of all normalized local-probe tables \(z_{M,f,D}\) (extended to a dummy local slot). For any Hermitian involution \(A\), inserting the orthogonal projection \((\Id + A_x)/2\) at a fresh site \(x \notin f(X)\) and sending \(x \to U\) shows that \(N + T_A N\) and \(N - T_A N\) belong to \(\R_{\ge 0}\mathcal P\) for every \(N \in \mathcal P\). Thus any extreme point \(N_* \in \mathrm{ext}(\mathcal P)\) factorizes quadratic remote moments, giving \(\mathrm{res}(N_*([]), r) = 0\) at \(r_i = N_*([], [i])\). By continuity and linearity of \(\mathrm{res}(\cdot, r)\), normalized local probes \(z_{M,f,D}\) achieve arbitrarily small residual at \(r\).
\end{itemize}
This completes the proof of Theorem~\ref{thm:selection}(1).

\subsection{Extension to energy-density minimizers on \(\Z^2\)}

To prove Theorem~\ref{thm:selection}(2), let \(\omega \in \Bulk(J,K) \cup \Min(J,K)\) on \(\Z^2\). By Theorem~\ref{thm:periodic-bragg}(1), every state in \(\Bulk(J,K)\) already lies in \(\Min(J,K)\), so it suffices to treat an arbitrary \(\omega \in \Min(J,K)\). The finite-graph proof above does not apply directly to \(\omega \in \Min(J,K)\) because restricting \(\omega\) to a large torus \(\Lambda_L\) incurs a boundary energy deficit scaling with the perimeter \(O(L)\) rather than tending to \(0\).

Instead, we exploit translation invariance to pack disjoint copies of a single local improvement at positive density:
\begin{enumerate}
  \item \emph{Uniform finite-region penalty.} Call a sequence of normalized states \((m_n)\) on finite boxes \((B_n)\) \emph{aligned} if \(p_n\) is asymptotically injective on \(\Z^2\) and makes every nontrivial elementary move on a \(\Z^2\)-bond a walk; call a word \(w\) on \(\Z^2\) \emph{routed} (in particular, \(E_{ab}(x)E_{ab}(y)\) for \(x \ne y\) and \(E_{ab}(x)E_{bc}(y)E_{ca}(z)\) for distinct \(x,y,z\)) if it is realized by a walk in every aligned sequence. If \(w\) is routed and \(\delta > 0\), then there exist a finite region \(F \subset \Z^2\) and a threshold \(k > 0\) such that for every finite box \(B\) containing the \(\Z^2\) bonds, injective on \(F\), and every state \(m \in \cE(B.X)\) with \(\re m(p_* w) < -\delta\), there exist a nontrivial elementary move \(u\) on a \(\Z^2\)-bond inside \(F\) and \(\varepsilon \in [0, 1]\) whose adjusted gain satisfies
  \[
    \mathcal J_u(m, \varepsilon) := r_u\bigl(\mathrm{jump}_u(\mu(p_\varepsilon)) - \mathrm{jump}_u(m)\bigr) - 8\varepsilon\sum_v r_v \ge k.
  \]
  Indeed, if no such \((F, k)\) existed, exhausting \(\Z^2\) with \(F_n\) and \(k_n = (n+1)^{-1} \to 0\) would force every nontrivial \(\Z^2\)-bond move to be a walk by~\eqref{eq:walk-transfer} (with \(d = 4\)), producing an aligned sequence whose limit violates the walk lower bound in the proof of Proposition~\ref{prop:signs}.
  \item \emph{Positive-density packing and dominated positive selectors.} Choose \(r \in \Nat\) so that \(F \cup \mathrm{supp}(w)\) fits inside the centered box \([-r, r]^2\), and pack \((n+3)^2\) pairwise disjoint translated copies of a buffered cell onto the even periodic torus \(\Lambda_{L_{r,n}}\) of side length \(m_{L_{r,n}} = (2r+2)(n+3)\). Because \(\Lambda_{L_{r,n}}\) is simple and every site has degree \(4\), each \(\mathcal J_u(m, \varepsilon)\) lower-bounds the actual net torus score gain of the corresponding local adjustment, and disjointness ensures that these lower bounds add across any subset of cells. Comparing against \(P_{L_{r,n}}(J,K)\) yields the exact subset inequality
  \[
    0 \le D_{r,n}(\xi) + \sum_{z \in S} k\bigl(\delta\,\re\xi([]) + \re(\mathrm{turn}_O \xi)(\tau_z w)\bigr)
  \]
  for every valid (possibly unnormalized) table \(\xi\), every rotation \(O \in O(3)\), and every subset \(S\) of cell origins, where \(D_{r,n}(\xi)\) is the torus energy deficit. Now let \(\mathrm{selected}(\omega)\) denote the set of normalized local states \(\eta\) for which there exist an additive positive map \(T\) on valid moment tables dominated by the identity (\(0 \le T \le \mathrm{id}\)) and \(t > 0\) such that \(T\omega = t\,\eta\). Applying the subset inequality sequentially to the translated selectors \(T_z = \mathrm{slide}_{-z}\,T\,\mathrm{slide}_z\) and \(\mathrm{id} - T_z\) across all \((n+3)^2\) cells (which requires neither independence nor commutativity of the selectors), translation invariance gives \(T_z\omega = t\,\mathrm{slide}_{-z}\eta\), so every cell contributes the same term \(t k(\delta + \re(\mathrm{turn}_O\eta)(w))\). Dividing by \((n+3)^2\) and letting \(n \to \infty\) sends \(D_{r,n}(\omega)/(n+3)^2 \to 0\) because \(\omega \in \Min(J,K)\) attains~\eqref{eq:box-pressure}, forcing \(\re(\mathrm{turn}_O\eta)(w) \ge -\delta\) for every \(\delta > 0\), \(O \in O(3)\), and \(\eta \in \mathrm{selected}(\omega)\).
  \item \emph{Remote-projection conditioning inside \(\mathrm{selected}(\omega)\).} For any Hermitian involution \(A\), the orthogonal projections \(P_\pm = (\Id \pm A)/2\) define remote conditioning maps on valid tables by
  \[
    (T_\pm \xi)(w) = \lim_{x \to U} \xi\bigl(O(w)\,(P_\pm)_x\bigr).
  \]
  Because \(x\) eventually avoids the finite support of \(w\), \(P_\pm\) commutes with \(O(w)\), so \(T_+\) and \(T_-\) are positive additive maps satisfying \(T_+ + T_- = \mathrm{id}\), hence \(0 \le T_\pm \le \mathrm{id}\). Letting \(\cS = \overline{\mathrm{conv}}\{\mathrm{remote}_U(\eta) : \eta \in \mathrm{selected}(\omega)\}\), these maps place both \(M + T_A M\) and \(M - T_A M\) directly inside the closed cone \(\R_{\ge 0}\cS\) for every \(M \in \cS\), without any finite-volume energy-excess estimate or telescoping step! Extreme points of \(\cS\) therefore factorize directly as in Lemma~\ref{lem:factorization}, and Lemma~\ref{lem:uniaxial-matrix} yields \(\mathrm{Uniaxial}(\mathrm{remote}_U(\omega))\), \(\mathrm{AxialSpectrum}(\mathrm{remote}_U(\omega))\), \(\mathrm{WeakAxes}(\omega)\), and \(\mathrm{NoDipole}(\omega)\) for every \(\omega \in \Min(J,K)\), completing Theorem~\ref{thm:selection}(2).
\end{enumerate}

%% file: infrared.tex
\section{Reflection Positivity and the Infrared Bound}\label{sec:infrared}

Throughout this section we assume \(K > 0\), \(K + 2J \ge 0\), and \(-J \ge 0\), equivalently \(-1/2 \le J/K \le 0\). Writing \(j = J/K \in [-1/2, 0]\) and \(\eta = 1 + 2j \in [0, 1]\), we derive a momentum-space infrared bound valid for every translation-invariant energy-density minimizer \(\omega \in \Min(J,K)\) on \(\Z^2\), and isolate the zero-momentum tensor Bragg weight \(\btens(\omega)\).

\subsection{Finite-volume Gaussian domination}

Let \(L \in \Nat\) be such that the torus side length \(m_L = L+3\) is even. Write \(t = K + 2J \ge 0\) and \(u_0 = -J \ge 0\), so that \(t + 2u_0 = K\). For a normalized wave function \(\psi \in \C^{\mathrm{Config}(\Lambda_L)}\), let
\[
  m_\psi(x, i) = \re\langle \psi, E_i(x)\psi\rangle,
  \qquad
  p_\psi(x,y; i, j) = \re\langle \psi, E_i(x) E_j(y)\psi\rangle
\]
for \(i, j \in \mathrm{Ind}\), and define the symmetric pair sum
\[
  q_\psi(x,y; i) = p_\psi(x,y; i, i) + p_\psi(x,y; i, i^*) + p_\psi(x,y; i^*, i) + p_\psi(x,y; i^*, i^*).
\]
Using \(T_{xy} = \sum_i E_i(x) E_{i^*}(y)\) and \(P_{xy} = \sum_i E_i(x) E_i(y)\) together with symmetry of \(\sum_i\) under \(i \mapsto i^*\), the single-bond gain~\eqref{eq:gain-def} rewrites exactly as
\begin{equation}\label{eq:bare-gain}
  g_{J,K}(\omega_\psi; x, y) = K - \mathrm{bare}_{t, u_0}(\psi; x, y),
\end{equation}
where
\[
  \mathrm{bare}_{t, u_0}(\psi; x, y) = -t \sum_{i\in\mathrm{Ind}} p_\psi(x,y; i, i) - \frac{u_0}{2} \sum_{i\in\mathrm{Ind}} q_\psi(x,y; i).
\]
We associate with each bond the nonnegative gradient levy and shifted cost
\[
  \mathrm{levy}_{t, u_0}(\psi; x, y) = \frac{K}{2} \sum_{i\in\mathrm{Ind}} \bigl(m_\psi(x,i) - m_\psi(y,i)\bigr)^2,
  \qquad
  \mathrm{cost}_{t, u_0} = \mathrm{bare}_{t, u_0} - \mathrm{levy}_{t, u_0}.
\]

We use the coefficient-matrix form of reflection positivity. The Kennedy--Lieb--Shastry trace inequality~\cite{kls1988} bounds the crossing term in terms of two positive square roots~\cite{ls2000}. Here we retain a squared difference of one-site expectations to control the gradient term.

Because \(m_L\) is even, any bond-midpoint reflection plane bisects \(\Lambda_L\) into two congruent halves \(L_0, R_0\) exchanged by a reflection involution \(\theta\), with crossing bonds \(\{(l_k, r_k)\}_{k\in I}\) (\(r_k = \theta(l_k)\)). Viewing \(\psi\) as a bipartite matrix \(Z \in \C^{\mathrm{Config}(L_0) \times \mathrm{Config}(R_0)}\) with \(\Tr(Z^\dagger Z) = 1\), we construct its two reflected purifications \(\psi_1, \psi_2\) (corresponding to the Hermitian positive semidefinite matrices \(\sqrt{Z Z^\dagger}\) and \(\sqrt{Z^\dagger Z}\) mapped across the reflection, normalized to unit mass). For any crossing bond \((l_k, r_k)\) and any single-site matrix \(A\), Cauchy--Schwarz on Hilbert--Schmidt inner products yields
\[
  2\,\re\langle \psi, A_{l_k} \overline{A}_{r_k} \psi\rangle + \bigl(\re\langle \psi, A_{l_k}\psi\rangle - \re\langle \psi, \overline{A}_{r_k}\psi\rangle\bigr)^2
  \le \re\langle \psi_1, A_{l_k} \overline{A}_{r_k} \psi_1\rangle + \re\langle \psi_2, A_{l_k} \overline{A}_{r_k} \psi_2\rangle.
\]
Applying this inequality to \(A = E_i\) (for the \(t\)-channel) and \(A = E_i + E_{i^*}\) (for the \(u_0\)-channel, where \(2\,\re\langle\psi, E_i\psi\rangle = \re\langle\psi, (E_i + E_{i^*})\psi\rangle\)), and summing over \(i \in \mathrm{Ind}\) with \(t \ge 0\) and \(u_0 \ge 0\), gives the crossing-bond reflection inequality
\begin{equation}\label{eq:cut-through}
  \mathrm{bare}_{t,u_0}(\psi_1; l_k, r_k) + \mathrm{bare}_{t,u_0}(\psi_2; l_k, r_k)
  \le 2\,\mathrm{cost}_{t,u_0}(\psi; l_k, r_k).
\end{equation}
On bonds strictly inside \(L_0\) or \(R_0\), both \(\mathrm{bare}\) and \(\mathrm{cost}\) cancel in reflected pairs \((e, \theta e)\) under \(\psi \mapsto (\psi_1, \psi_2)\). Summing over all bonds of \(E_L\) shows that both \(\mathrm{total}(\mathrm{cost})\) and \(\mathrm{total}(\mathrm{bare})\) are subadditive under every bond-midpoint reflection:
\[
  \mathrm{total}(\mathrm{cost})(\psi_1) + \mathrm{total}(\mathrm{cost})(\psi_2) \le 2\,\mathrm{total}(\mathrm{cost})(\psi),
\]
and the same for \(\mathrm{total}(\mathrm{bare})\).

\begin{proposition}[Finite-volume Gaussian domination]\label{prop:gaussian}
Let \(m_L = L+3\) be even, \(K + 2J \ge 0\), and \(-J \ge 0\). For every finite-family (possibly unnormalized) state \(m\) on \(\Lambda_L\), every real single-site matrix \(A \in M_3(\R) \subset \mathrm{Mat}\), and every real auxiliary field \(v : \Lambda_L \to \R\),
\begin{equation}\label{eq:gaussian}
\begin{aligned}
  \mathrm{score}_{J,K}(E_L; m)
  &+ K \sum_{(x,y)\in E_L} \left[ (v_x - v_y)\,\re m(A_x - A_y) - \frac{1}{2}(v_x - v_y)^2 \fnorm{A}^2\,\re m([]) \right] \\
  &\le P_L(J,K)\, m_L^2\, \re m([]),
\end{aligned}
\end{equation}
where \(\fnorm{A}^2 = \sum_{a,b} A_{ab}^2\) and \(P_L(J,K)\) is the maximum torus gain density~\eqref{eq:box-pressure}.
\end{proposition}

\begin{proof}
We perform a two-stage minimization on the compact unit sphere \(\{\varphi : \norm{\varphi}^2 = 1\}\): first minimize \(\mathrm{total}(\mathrm{cost})(\varphi)\), and among its minimizers choose \(\varphi_*\) minimizing \(\mathrm{total}(\mathrm{bare})(\varphi)\). For every bond \((x, y) \in E_L\), let \(\varphi_1, \varphi_2\) be the two purifications of \(\varphi_*\) across the reflection plane bisecting \((x,y)\). By subadditivity and the first-stage optimality of \(\varphi_*\), both \(\varphi_1\) and \(\varphi_2\) are also minimizers of \(\mathrm{total}(\mathrm{cost})\). By the second-stage optimality of \(\varphi_*\), we must therefore have equality \(\mathrm{total}(\mathrm{bare})(\varphi_1) + \mathrm{total}(\mathrm{bare})(\varphi_2) = 2\,\mathrm{total}(\mathrm{bare})(\varphi_*)\). Internal bonds cancel in reflected pairs, while each crossing-bond defect is nonpositive, so equality of the totals forces every crossing-bond defect to vanish; by~\eqref{eq:cut-through}, this forces \(\mathrm{levy}_{t,u_0}(\varphi_*; x, y) = 0\) on every bond \((x,y) \in E_L\). Thus \(\mathrm{total}(\mathrm{bare})(\varphi_*) = \mathrm{total}(\mathrm{cost})(\varphi_*) \le \mathrm{total}(\mathrm{cost})(\psi)\) for every unit vector \(\psi\).

For any real matrix \(A\) and real field \(v\), completing the square entrywise on each bond \((x,y)\) gives
\[
  K\left[ (v_x - v_y)\,\re\omega_\psi(A_x - A_y) - \frac{1}{2}(v_x - v_y)^2 \fnorm{A}^2 \right]
  \le \mathrm{levy}_{t,u_0}(\psi; x, y).
\]
Summing over \(E_L\) and using~\eqref{eq:bare-gain} together with \(\mathrm{score}_{J,K}(E_L;\omega_{\varphi_*}) \le P_L(J,K)\,m_L^2\) yields~\eqref{eq:gaussian} for every pure state \(\omega_\psi\). Summing over a finite-family representation extends~\eqref{eq:gaussian} to arbitrary unnormalized states \(m\).
\end{proof}

Note that the auxiliary field \(v\) in Proposition~\ref{prop:gaussian} is purely a variational probe inside the proof; all physical Hamiltonians and public theorems remain strictly zero-field.

\subsection{Weak local measurements and the first-moment bound}

Proposition~\ref{prop:gaussian} applies on finite even tori; to transfer it to an arbitrary translation-invariant energy-density minimizer \(\omega \in \Min(J,K)\) (without assuming convergence from periodic ground states), we pack disjoint two-outcome quantum instruments at positive density.

Let \(X\) be a finite region embedded via \(p : X \hookrightarrow \Z^2\) with finite bond set \(E \subset X \times X\) and interior subset \(S \subset X\) such that \(E\) consists of all nearest-neighbor \(\Z^2\)-bonds touching \(S\) (embedded inside \(X\)). A \emph{two-outcome local instrument} supported on \(S\) consists of Kraus operators \(K_+, K_- \in \mathrm{Op}(X)\) satisfying \(K_+^\dagger K_+ + K_-^\dagger K_- = \Id\) together with real fields \(v_+, v_- : X \to \R\) that are \emph{quiet} outside \(S\): for every \(x \in X \setminus S\), \(v_\pm(x) = 0\) and \(K_\pm\) commutes with every \(E_i(x)\).

On a large even torus \(\Lambda_{L_n}\) packed with \(N_n = \Theta(m_{L_n}^2)\) pairwise disjoint translated copies of \(X\) (separated so that no torus bond touches two copies' interiors \(S\)), sequentially applying the \(N_n\) commuting instruments yields \(2^{N_n}\) unnormalized post-measurement branches \(m_\alpha\) whose sum preserves normalization. Applying Proposition~\ref{prop:gaussian} to each branch \(m_\alpha\) with the summed outcome-dependent field \(\sum_r v_{\alpha_r}^{(r)}\) and summing over all \(2^{N_n}\) outcomes cancels all bonds outside the \(N_n\) copies (because \(K_+^\dagger K_+ + K_-^\dagger K_- = \Id\) and quiet operators commute with distant bonds) without requiring statistical independence between copies. Dividing by \(N_n\), using translation invariance of \(\omega\), and sending \(n \to \infty\) eliminates the torus seam error \(4B_{J,K}/m_{L_n}\) together with the energy-density deficit \(P_{L_n}(J,K) + e_{J,K}(\omega) \to 0\), leaving the exact thermodynamic instrument inequality
\begin{equation}\label{eq:measure-bound}
  \sum_{b\in\{+,-\}} \left[ \mathrm{score}_{J,K}(E; \mu_b) + K \sum_{(x,y)\in E} \mathrm{off}(\mu_b; A, v_b; x, y) \right]
  \le \mathrm{score}_{J,K}(E; \mu),
\end{equation}
where \(\mu = p^* \omega\), \(\mu_b(w) = \mu(K_b^\dagger O(w) K_b)\), and \(\mathrm{off}(\mu_b; A, v_b; x, y)\) is the summand in~\eqref{eq:gaussian}.

To differentiate~\eqref{eq:measure-bound} at zero measurement strength without square roots, let \(F \in \mathrm{Op}(X)\) commute with \(E_i(x)\) for all \(x \notin S\), let \(v : X \to \R\) vanish outside \(S\), and for \(t \in \R\) set \(Q = t F\). Since \(\Id + Q^\dagger Q\) is strictly positive definite, we form the exactly normalized rational Kraus operators
\begin{equation}\label{eq:rational-kraus}
  U = (\Id - Q^\dagger Q)(\Id + Q^\dagger Q)^{-1},
  \qquad
  V = 2 Q (\Id + Q^\dagger Q)^{-1},
  \qquad
  K_\pm = \frac{1 + \ii}{2}(U \pm V),
\end{equation}
paired with fields \(v_\pm = \pm 2 t v\). Direct algebra confirms \(K_+^\dagger K_+ + K_-^\dagger K_- = U^\dagger U + V^\dagger V = \Id\) identically for all \(t \in \R\), while for any operator \(B\),
\[
  K_+^\dagger B K_+ + K_-^\dagger B K_- = U^\dagger B U + V^\dagger B V,
  \qquad
  K_+^\dagger B K_+ - K_-^\dagger B K_- = U^\dagger B V + V^\dagger B U.
\]
Writing \(B = \sum_{(x,y)\in E} (v_x - v_y)(A_x - A_y)\), dividing~\eqref{eq:measure-bound} by \(4 t^2 > 0\) for \(t \ne 0\), and taking the continuous limit \(t \to 0\) (after the thermodynamic limit has already been taken!) yields the thermodynamic first-moment inequality:

\begin{proposition}[Thermodynamic first-moment bound]\label{prop:first-moment}
Let \(K + 2J \ge 0\), \(-J \ge 0\), and \(\omega \in \Min(J,K)\). Let \((p, E, S)\) be a finite neighborhood in \(\Z^2\) as above, \(A \in M_3(\R)\), \(v : X \to \R\), and \(F \in \mathrm{Op}(X)\) quiet outside \(S\). With \(H = H_E(J,K)\) and \(B = \sum_{(x,y)\in E}(v_x - v_y)(A_x - A_y)\),
\begin{equation}\label{eq:first-moment}
  K \left[ \re\,\omega(F^\dagger B + B F) - \frac{1}{2}\fnorm{A}^2 \sum_{(x,y)\in E} (v_x - v_y)^2 \right]
  \le \re\,\omega\!\left( F^\dagger H F - \frac{1}{2}\bigl(F^\dagger F H + H F^\dagger F\bigr) \right).
\end{equation}
\end{proposition}

Notice that \(H = H_E(J,K)\) contains only the finite set of bonds touching \(S\), requiring no assumption that \(\omega\) is an eigenstate of a formal infinite-volume Hamiltonian. Setting \(A = 0\) and \(v = 0\) already yields the local variational stability inequality \(\re\,\omega(F^\dagger H F - \half(F^\dagger F H + H F^\dagger F)) \ge 0\), which we use in Section~\ref{sec:certificates} to deduce local stationarity.

\subsection{Fourier functionals and zero-mode isolation}

We now normalize \(K = 1\) (by rescaling \(H\) by \(K > 0\), which preserves \(\Min\) via \(\omega \in \Min(J,K) \iff \omega \in \Min(J/K, 1)\)) and write \(j = J/K \in [-1/2, 0]\), \(\eta = 1 + 2j \in [0, 1]\).

First, averaging any \(\omega \in \Min(j, 1)\) sequentially under the horizontal reflection \((x_1,x_2)\mapsto(-x_1,x_2)\), vertical reflection \((x_1,x_2)\mapsto(x_1,-x_2)\), and axis exchange \((x_1,x_2)\mapsto(x_2,x_1)\) produces a state \(\nu \in \Min(j, 1)\) invariant under the full square-lattice point group \(D_4\) (without assuming any spin-rotation invariance). Because \(I_\omega(B_m)\) is invariant under every point-group reflection of \(\Z^2\) and \(\btens(\omega) = \lim_{m\to\infty} I_\omega(B_m)\) is affine in \(\omega\), this symmetrization preserves the exact Bragg intensity: \(\btens(\nu) = \btens(\omega)\).

For any local state \(\omega\), define the normalized quadrupole correlation kernel and auxiliary pair--swap correlation
\begin{equation}\label{eq:qd-def}
  q_\omega(x,y) = \frac{1}{20}\tau_\omega(x,y) = \frac{\re\omega(T_{xy} + P_{xy})}{10} - \frac{1}{15},
  \qquad
  d_\omega(x,y) = \frac{\re\omega(P_{xy} - T_{xy})}{6}.
\end{equation}
On the diagonal \(x = y\), \(T_{xx} = 3\Id\) and \(P_{xx} = \Id\) as ordered matrix-unit sums, giving \(q_\omega(x,x) = 1/3\). On a nearest-neighbor bond of a \(D_4\)-symmetric state \(\omega \in \Min(j,1)\), set \(c = q_\omega(0, e_0) = q_\omega(0, e_1)\) and \(d = d_\omega(0, e_0) = d_\omega(0, e_1)\). By~\eqref{eq:neg-bond} and~\eqref{eq:qd-def}, the normalized single-bond gain and energy density are
\begin{equation}\label{eq:bond-gain-cd}
  g_{j,1}(\omega; 0, e_a) = \frac{4}{3} + 5c + 3\eta d,
  \qquad
  e_{j,1}(\omega) = -2\left(\frac{4}{3} + 5c + 3\eta d\right).
\end{equation}

Next, for finitely supported real functions \(f, v : \Z^2 \to \R\), substitute \(A = Q^{ab} \in M_3(\R)\) and \(F = \sum_x f_x Q_x^{ab}\) into Proposition~\ref{prop:first-moment} and sum over all nine pairs \((a,b) \in C^2\). Direct algebraic contraction over \(C^2\) gives:
\begin{itemize}
  \item \(\sum_{a,b} \fnorm{Q^{ab}}^2 = \sum_{a,b} \Tr\bigl((Q^{ab})^2\bigr) = 20\);
  \item \(\sum_{a,b} \re\omega(F^\dagger B + B F) = 40 \sum_{\langle x,y\rangle} (v_x - v_y)\sum_z f_z \bigl(q_\omega(z, x) - q_\omega(z, y)\bigr)\);
  \item for each bond \((x,y) \in E\), the summed double commutator localizes onto \((x,y)\) as
  \[
    \sum_{a,b} \re\omega\!\left( F^\dagger H_{xy} F - \frac{1}{2}(F^\dagger F H_{xy} + H_{xy} F^\dagger F) \right)
    = 30\bigl[ u_{xy}(f_x - f_y)^2 + w_{xy}(f_x + f_y)^2 \bigr],
  \]
  where for a \(D_4\)-symmetric state the channel coefficients are direction-independent:
  \begin{equation}\label{eq:uw-def}
    u = -j(c - d),
    \qquad
    w = (1 + j)(c + d).
  \end{equation}
\end{itemize}
Dividing~\eqref{eq:first-moment} by \(10\) and rewriting the left-hand side via the nonnegative lattice Laplacian \((\Delta q)(x) = \sum_{a=0}^1 \bigl(2 q(x) - q(x+e_a) - q(x-e_a)\bigr)\) (with \(q(x) = q_\omega(0,x)\)) yields the real-space quadratic bound
\begin{equation}\label{eq:kernel-bound}
  4 \sum_{x,y\in\Z^2} v_x f_y\,(\Delta q)(x - y)
  \le \sum_{\langle x,y\rangle} (v_x - v_y)^2
    + 3 \sum_{\langle x,y\rangle} \bigl[ u(f_x - f_y)^2 + w(f_x + f_y)^2 \bigr].
\end{equation}

Let \(\mathbb T^2 = \mathbb S^1 \times \mathbb S^1\) denote the Brillouin zone (writing \(k = (\ee^{\ii\theta_1}, \ee^{\ii\theta_2})\), with zero momentum at \(1 = (1,1)\) and cosine modes \(\mathrm{cs}_x(k) = \re(k_1^{x_1} k_2^{x_2}) = \cos(\theta_1 x_1 + \theta_2 x_2)\)), and set \(\gamma(k) = \half(\cos\theta_1 + \cos\theta_2)\). Let \(\cI\) be the uniform Brillouin-zone average on \(C(\mathbb T^2, \R)\), constructed as the weak limit of uniform finite-grid averages. Using positive semidefiniteness of \(q\) and \(\Delta q\) together with Fej\'er kernels on \(B_{L+3}\), weak compactness produces positive linear functionals \(S, M : C(\mathbb T^2,\R) \to \R\) whose cosine moments are \(S(\mathrm{cs}_x) = q(x)\) and \(M(\mathrm{cs}_x) = (\Delta q)(x)\). Testing~\eqref{eq:kernel-bound} with window-truncated cosine and sine waves \(f_x = \chi_L(x)\cos(\theta_1 x_1 + \theta_2 x_2)\), \(v_x = t f_x\) (and the corresponding sine wave, summed to remove cross-phase oscillations) gives, for every \(L \in \Nat\), \(k \in \mathbb T^2\), and \(t \in \R\),
\[
  4 t\, \mathrm{Fej}_L(\Delta q)(k) \le t^2 D_L(k) + 3 D_{L; u, w}(k),
\]
where \(D_L(k) \to D(k) = 4(1 - \gamma(k))\) and \(D_{L;u,w}(k) \to D_{u,w}(k) = 4\bigl[u(1-\gamma(k)) + w(1+\gamma(k))\bigr]\) uniformly on \(\mathbb T^2\) as \(L \to \infty\). Setting \(t = 0\) and letting \(L \to \infty\) proves \(D_{u,w}(k) \ge 0\) for all \(k \in \mathbb T^2\); evaluating at \(k = (-1,-1)\) (\(\gamma = -1\)) and \(k = (1,1)\) (\(\gamma = 1\)) yields
\begin{equation}\label{eq:uw-nonneg}
  u \ge 0, \qquad w \ge 0
  \qquad (\text{hence } d \le c \text{ whenever } j < 0).
\end{equation}
Minimizing the quadratic in \(t\) yields \(\mathrm{Fej}_L(\Delta q)(k) \le \sqrt{\frac{3}{4} D_L(k) D_{L;u,w}(k)}\), and passing to the weak limit \(L \to \infty\) produces the thermodynamic infrared bound:
\begin{equation}\label{eq:ir-bound}
  M(f) \le \cI\!\left( f\,\sqrt{\frac{3}{4}\, D\, D_{u,w}} \right)
  \qquad\text{for every } f \in C(\mathbb T^2,\R) \text{ with } f \ge 0.
\end{equation}

Finally, to extract a lower bound on \(\btens(\omega)\) from~\eqref{eq:ir-bound} without evaluating singular integrands at \(k = 1\), define the smoothing symbol \(s(k) = (1 + \gamma(k))/2 \in [0,1]\) (which satisfies \(s(k) < 1\) for all \(k \ne 1\)) and the polynomial high-pass filter
\[
  H_n(k) = \frac{1}{8}\sum_{r=0}^{n-1} s(k)^r.
\]
Since \(D(k) H_n(k) = 4(1 - \gamma(k)) H_n(k) = (1 - s(k))\sum_{r=0}^{n-1} s(k)^r = 1 - s(k)^n\), every real linear combination \(W\) of cosine modes \(\mathrm{cs}_x\) satisfies the exact identity
\begin{equation}\label{eq:harmonic-extract}
  M(H_n W) = S(D H_n W) = S(W) - S(s^n W).
\end{equation}
For every nonempty finite window \(F \subset \Z^2\), its Fej\'er aperture \(A_F(k) = \abs{\abs{F}^{-1}\sum_{x\in F} k^x}^2 \ge 0\) obeys \(A_F(1) = 1\) and \(S(A_F) = I_\omega(F)/20\).

\begin{proposition}[Zero-mode isolation]\label{prop:zero-mode}
Let \(\omega \in \TI\) with spectral functionals \(S\) for \(q\) and \(M\) for \(\Delta q\). If \(W\) is a real linear combination of cosine modes with \(W(1) \le 1\) and \(B \in \R\) satisfies \(M(H_n W) \le B\) for all \(n \in \Nat\), then
\begin{equation}\label{eq:zero-mode}
  20\,\bigl(S(W) - B\bigr) \le \btens(\omega).
\end{equation}
\end{proposition}

\begin{proof}
Fix any nonempty finite window \(F \subset \Z^2\) and suppose for contradiction that \(\varepsilon := S(W) - B - I_\omega(F)/20 > 0\). Since \(W(1) \le 1 = A_F(1)\) and \(0 \le s(k) < 1\) for all \(k \ne 1\), the open sets \(U_n = \{k \in \mathbb T^2 : s(k)^n(W(k) - A_F(k)) < \varepsilon\}\) form an increasing open cover of the compact space \(\mathbb T^2\). Hence there exists \(n \in \Nat\) such that \(s^n (W - A_F) < \varepsilon\) everywhere on \(\mathbb T^2\). Because \(s^n \le 1\) and \(A_F \ge 0\), this implies \(s^n W \le A_F + \varepsilon\cdot 1\) on \(\mathbb T^2\). Applying the positive linear functional \(S\) (which satisfies \(S(1) = q(0) = 1/3\)) yields
\[
  S(s^n W) \le S(A_F) + \varepsilon S(1) = \frac{I_\omega(F)}{20} + \frac{\varepsilon}{3} < \frac{I_\omega(F)}{20} + \varepsilon = S(W) - B.
\]
By~\eqref{eq:harmonic-extract}, \(M(H_n W) = S(W) - S(s^n W) > B\), contradicting the hypothesis \(M(H_n W) \le B\). Therefore \(20(S(W) - B) \le I_\omega(F)\) for every finite window \(F\), and taking \(F = B_m\) as \(m \to \infty\) yields~\eqref{eq:zero-mode}.
\end{proof}

%% file: certificates.tex
\section{Finite Certificates and Proof of Nematic Order}\label{sec:certificates}

We now assemble the four exact finite certificates that convert Proposition~\ref{prop:zero-mode} into Theorem~\ref{thm:nematic} throughout the closed interval \(-1/2 \le J/K \le -979/2000\). As in Section~\ref{sec:infrared}, we normalize \(K = 1\), pass to a \(D_4\)-symmetric minimizer \(\omega \in \Min(j, 1)\) with the same Bragg weight \(\btens(\omega)\), and set
\[
  j = \frac{J}{K} \in \left[-\frac{1}{2}, -\frac{979}{2000}\right],
  \qquad
  \eta = 1 + 2j \in \left[0, \frac{21}{1000}\right],
  \qquad
  s = \frac{21}{1000} - \eta \in \left[0, \frac{21}{1000}\right].
\]
Recall from~\eqref{eq:bond-gain-cd} and~\eqref{eq:uw-def} that \(c = q_\omega(0, e_0)\), \(d = d_\omega(0, e_0)\), \(u = -j(c-d) \ge 0\), and \(w = (1+j)(c+d) \ge 0\).

\subsection{Fourier filter and affine infrared budget}

A naive application of~\eqref{eq:ir-bound} with \(W \equiv 1\) fails to establish a positive condensate weight in two dimensions because the unfiltered fluctuation integral \(\frac{\sqrt{3}}{2}\cI(\sqrt{D_{u,w}/D})\) exceeds \(q(0) = 1/3\) near the reflection-positivity boundary. Instead, we choose a \(D_4\)-symmetric real cosine polynomial \(W\) supported on the nine lattice symmetry orbits with Manhattan distance \(\abs{x_1} + \abs{x_2} \le 4\) (41 lattice offsets in total). Its orbit-summed coefficients, with common denominator \(10^{11}\), are recorded in Table~\ref{tab:filter}; they sum to \(10^{11}\), so \(W(1) = 1\).

\begin{table}[ht]
\centering
\caption{Orbit-summed Fourier coefficients of the \(D_4\)-symmetric low-pass filter \(W(k) = 10^{-11}\sum_o W_o\,\overline{\mathrm{cs}}_o(k)\), where \(\overline{\mathrm{cs}}_o(k) = \abs{o}^{-1}\sum_{x\in o} \mathrm{cs}_x(k)\).}
\label{tab:filter}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Orbit representative \(x\) & \(\abs{x}_1\) & Orbit size \(\abs{o}\) & Orbit weight \(W_o\) & Per-offset weight (approx.) \\
\midrule
\((0,0)\) & \(0\) & \(1\) & \(6{,}071{,}226{,}903\) & \(0.06071226903\) \\
\((1,0)\) & \(1\) & \(4\) & \(19{,}772{,}528{,}971\) & \(0.04943132243\) \\
\((1,1)\) & \(2\) & \(4\) & \(17{,}311{,}470{,}046\) & \(0.04327867512\) \\
\((2,0)\) & \(2\) & \(4\) & \(12{,}431{,}590{,}325\) & \(0.03107897581\) \\
\((2,1)\) & \(3\) & \(8\) & \(21{,}336{,}935{,}551\) & \(0.02667116944\) \\
\((2,2)\) & \(4\) & \(4\) & \(6{,}636{,}186{,}587\) & \(0.01659046647\) \\
\((3,0)\) & \(3\) & \(4\) & \(5{,}742{,}736{,}816\) & \(0.01435684204\) \\
\((3,1)\) & \(4\) & \(8\) & \(9{,}267{,}664{,}950\) & \(0.01158458119\) \\
\((4,0)\) & \(4\) & \(4\) & \(1{,}429{,}659{,}851\) & \(0.00357414963\) \\
\midrule
Total & & \(41\) & \(100{,}000{,}000{,}000\) & \(W(1) = 1\) \\
\bottomrule
\end{tabular}
\end{table}

Because \(W\) is not globally nonnegative on \(\mathbb T^2\), we dominate it pointwise by a real cosine polynomial majorant \(R\) of support \([-10,10]^2\) (coefficients scaled by \(10^{18}\)) certified by three exact discrete autocorrelation identities packed into single large integers with radix \(b = 2^{80}\):
\begin{equation}\label{eq:filter-sos}
  0 \le R(k) \le 1.000001,
  \qquad
  W(k) \le R(k)
  \qquad\text{for all } k \in \mathbb T^2.
\end{equation}
On the common scale \(10^{18}\), each target difference \(p \in \{R,\, R - W,\, 1.000001 - R\}\) is certified via an exact lattice-coefficient identity \(p + e = a\,\delta_0 + \sum_j t_j * \widetilde t_j\) together with \(\norm{e}_1 \le a\), where \(\sum_j t_j * \widetilde t_j\) has nonnegative Fourier transform (\(22\) squares for \(R\), \(8\) for \(R-W\), and \(5\) for \(1.000001-R\)), \(e = 0\) for \(R\), and \(\abs{\widehat e(k)} \le \norm{e}_1 \le a\) absorbs the signed rounding residual \(e\) into the constant reserve \(a\).

For every \(n \in \Nat\), since \(H_n \ge 0\), \(W \le R\), and \(R \ge 0\), the infrared bound~\eqref{eq:ir-bound} yields
\begin{equation}\label{eq:ir-majorant}
\begin{aligned}
  M(H_n W) &\le M(H_n R)
  \le \cI\!\left( H_n R\,\sqrt{\tfrac{3}{4}\, D\, D_{u,w}} \right) \\
  &= \cI\!\left( 4 H_n \sqrt{1-\gamma}\; R\,\sqrt{\tfrac{3}{4}\bigl(u(1-\gamma) + w(1+\gamma)\bigr)} \right).
\end{aligned}
\end{equation}
To bound the square root affinely in \((u, w)\) without evaluating nonlinear integrals at each coupling, set \(x = 1-\gamma \in [0, 2]\) and introduce the nonnegative polynomials
\[
  A(\gamma) = \frac{1}{5}\left(1 - \frac{x}{7}\right),
  \qquad
  P(\gamma) = \frac{15}{16}\left(1 + \frac{x}{7} + \frac{x^2}{49} + \frac{x^3}{245}\right).
\]
Direct polynomial expansion gives \(4 A(\gamma) P(\gamma) - \frac{3}{4} = \frac{3}{6860} x^3(1+\gamma) \ge 0\) on \(\mathbb T^2\), so AM--GM yields the pointwise affine bound
\[
  \sqrt{\frac{3}{4}\bigl(u(1-\gamma) + w(1+\gamma)\bigr)}
  \le A(\gamma) + u\,P(\gamma)(1-\gamma) + w\,P(\gamma)(1+\gamma).
\]

To remove the \(n\)-dependence and the inverse-square-root singularity \((1-\gamma)^{-1/2}\) simultaneously using only finite polynomials, let \(b_m = 4^{-m}\binom{2m}{m}\) and \(T_M(\gamma) = \sum_{m=0}^{M-1} b_m \gamma^m\) be the truncated binomial series of \((1-\gamma)^{-1/2}\). Because \(4(1-\gamma)H_n = 1 - s^n\) with \(s = (1+\gamma)/2 \in [0, 1]\), every odd truncation \(2N+1 \ge n\) dominates the regularized high-pass kernel uniformly on \(\mathbb T^2\):
\[
  4 H_n(k) \sqrt{1 - \gamma(k)} \le T_{2N+1}\bigl(\gamma(k)\bigr)
  \qquad\text{for all } k \in \mathbb T^2.
\]
Indeed, the left-hand side vanishes at \(\gamma = 1\); for \(\gamma \le 0\), \(\sqrt{1-\gamma}\,T_{2N+1}(\gamma) \ge 1 \ge 1 - s^n\); and for \(0 \le \gamma < 1\), \(\sqrt{1-\gamma}\,T_{2N+1}(\gamma) \ge 1 - \gamma^{2N+1} \ge 1 - s^n\) since \(\gamma \le s\) and \(2N+1 \ge n\). Fix the truncation order \(i = 192\) (\(2i = 384\)) and set \(N = i + n \ge i\), splitting \(T_{2N+1} = T_{384} + \mathrm{rest}_{i,N}\), where
\[
  \mathrm{rest}_{i,N} = T_{2N+1} - T_{2i}
  = \sum_{m=i}^{N-1} \bigl(b_{2m}\gamma^{2m} + b_{2m+1}\gamma^{2m+1}\bigr) + b_{2N}\gamma^{2N} \ge 0
\]
is pointwise nonnegative on \(\mathbb T^2\). The finite part \(\cI(T_{384} R\, f)\) for \(f \in \{A,\, P(1-\gamma),\, P(1+\gamma)\}\) is evaluated exactly in rotated integer coordinates: since \(2\gamma(k) = 2\cos(\frac{\theta_1+\theta_2}{2})\cos(\frac{\theta_1-\theta_2}{2})\), for every offset \(x = (x_1, x_2) \in \Z^2\) with \(a = \abs{x_1+x_2}\) and \(b = \abs{x_1-x_2}\),
\[
  \cI\bigl(\gamma^m \mathrm{cs}_x\bigr)
  = 4^{-m} \binom{m}{(m-a)/2} \binom{m}{(m-b)/2}
\]
when \(a, b \le m\) and \(m \equiv a \equiv b \pmod{2}\), and \(0\) otherwise. Folding the coefficients of \(R\) onto the \(66\) distinct \((a, b)\) orbits reduces all three finite moments to exact integer sums. For the remainder \(\mathrm{rest}_{i,N}\), setting \(E_i = b_{2i} b_i^2\) and telescoping the exact recurrence \(32(m+1)^3 E_{m+1} = (4m+1)(4m+3)(2m+1) E_m\) yields the uniform \(N\)-independent bounds
\[
  \cI(\mathrm{rest}_{i,N}) \le (2i+2)\,E_i,
  \qquad
  \cI\bigl(\mathrm{rest}_{i,N}(1-\gamma)\bigr) \le E_i.
\]
Combining these two tail bounds with \(0 \le R \le r = 1.000001\), \(A(\gamma) \le 1/5\), \(P(\gamma) \le 21/16\), and \(P(\gamma)(1+\gamma) \le 15/8\) proves the exact certified affine budget:

\begin{proposition}[Certified infrared budget]\label{prop:budget}
For every \(D_4\)-symmetric \(\omega \in \Min(j, 1)\) with \(-1/2 \le j \le 0\) and every \(n \in \Nat\),
\begin{equation}\label{eq:budget}
  M(H_n W) \le B(u, w) := \frac{5102726}{10^8} + \frac{284435}{10^7}\,u + \frac{4655827}{10^7}\,w.
\end{equation}
\end{proposition}

\subsection{Width-three strip state and variational bound}

To show that \(S(W) - B(u, w)\) is strictly positive, we need a strong lower bound on the ground-state bond gain \(5c + 3\eta d\) throughout \(\eta \in [0, 21/1000]\). We construct an explicit translation-invariant variational state on \(\Z^2\) by tiling the plane with parallel horizontal strips of width \(3\) and coupling adjacent strips across every seam via a real orthogonal two-site gate \(G\) (Figure~\ref{fig:certificates}, left).

We regard the columns of each strip as sites of a chain and use the finitely correlated states of Fannes, Nachtergaele, and Werner~\cite{fnw1992}. For a related certified variational energy bound using matrix product states in the spin-\(1/2\) problem, see Chadha et al.~\cite{chadha2026}. Our translation-invariant strip state uses a completely positive reset term, \(3^3 = 27\) column basis configurations \(s \in C^3\), and an \(11\)-dimensional auxiliary space \(\mathrm{Aux} = \{0,\dots,10\}\). The unnormalized integer Kraus tensors \(T_{a,s,b} \in \Z\) (\(a, b \in \mathrm{Aux}\), \(s \in C^3\)) and positive stationary weights \(p_a \in \Z_{>0}\) (\(\sum_a p_a = M = 2^{51}\)) are given explicitly, together with an integer scaling factor \(N = M^2 + 2^{67}\). To eliminate floating-point normalization error completely, the residual trace and stationarity defects
\[
  R_{ac} = N\delta_{ac} - \sum_{s,b} T_{a,s,b} T_{c,s,b},
  \qquad
  Z_{bd} = N p_b \delta_{bd} - \sum_{a,s} p_a T_{a,s,b} T_{a,s,d}
\]
are absorbed into an exact \emph{reset completion}: both \(R\) and \(Z\) are verified to be symmetric and diagonally dominant (hence positive semidefinite) with \(\sum_b Z_{bb} = \sum_a p_a R_{aa} = q > 0\), so adding the completely positive reset term \(R_{ac} Z_{bd}/(Nq)\) on the reference column pair \(s = t = (0,0,0)\) produces an \emph{exact} trace-preserving completely positive transfer channel with exact stationary density matrix \(\rho = \diag(p_a / M)\). Every single-site, vertical-bond, and horizontal-bond two-point reduced density matrix of the strip is then represented by exact finite integer contractions, verified in the Lean kernel by radix-packed integer matrix identities.

Adjacent strips are coupled across the seam between row \(2\) of one strip and row \(0\) of the next by applying an exact real orthogonal two-site unitary \(G\) to each vertical seam pair (Figure~\ref{fig:certificates}, left). Explicitly, \(G\) acts as the identity on the six unequal-color two-site basis states and acts on the equal-color subspace \(\mathrm{span}\{\lvert 00\rangle, \lvert 11\rangle, \lvert 22\rangle\}\), with rational parameter \(t = 492099 / 10^7\) and integer denominator \(g = 10^{14} + 2\cdot 492099^2 = 100{,}484{,}322{,}851{,}602\), as the exact Cayley orthogonal rotation:
\[
  G = \Id_6 \oplus \frac{1}{g}\begin{pmatrix}
    10^{14} - 2\cdot 492099^2 & -2\cdot 10^7\cdot 492099 & -2\cdot 10^7\cdot 492099 \\
    2\cdot 10^7\cdot 492099 & 10^{14} & -2\cdot 492099^2 \\
    2\cdot 10^7\cdot 492099 & -2\cdot 492099^2 & 10^{14}
  \end{pmatrix}.
\]
Because the seam gates act on pairwise disjoint vertical bonds, they commute mutually and preserve strict locality: every bond on \(\Z^2\) touches at most two seam gates, so the expectation of \(T_{xy}\) and \(P_{xy}\) on all six distinct bond classes in the width-\(3\) fundamental domain (three horizontal and three vertical) reduces to finite integer sums over the verified strip marginals. Averaging the three vertically shifted restrictions of a larger finite strip stack to the torus \(\Lambda_L\) and bounding the wrap-around bonds via \(4B_{J,K}/(L+3) \to 0\) (requiring no divisibility of \(L+3\) by \(3\)) compares the resulting variational gain density against any \(D_4\)-symmetric minimizer \(\omega \in \Min(j, 1)\) via~\eqref{eq:bond-gain-cd}, proving:

\begin{proposition}[Certified variational gain bound]\label{prop:strip}
For every \(D_4\)-symmetric \(\omega \in \Min(j, 1)\) with \(\eta = 1 + 2j \ge 0\),
\begin{equation}\label{eq:strip-bound}
  D_\eta(\omega) := 5c + 3\eta d - \left(\frac{7594835284}{10^{10}} + \frac{1754673210}{10^{10}}\,\eta\right) \ge 0.
\end{equation}
\end{proposition}

At the boundary \(j = -1/2\) (\(\eta = 0\)), Proposition~\ref{prop:strip} gives \(c \ge 0.15189670568\) and hence the rigorous ground-state energy density upper bound \(e_{-1/2, 1} \le -2(\frac{4}{3} + 0.7594835284) \simeq -4.18563372347\) (with \(K=1\)), improving substantially over product-state or mean-field trial wave functions.

\subsection{Stationarity constraints and five certified Gram patches}

The target margin \(S(W) - B(u, w)\) is an explicit affine function of the nine two-site quadrupole correlations \(q_\omega(0, x)\) (\(\abs{x}_1 \le 4\)) and the nearest-neighbor correlation \(d = d_\omega(0, e_0)\). Because the infrared bound alone cannot lower-bound longer-range correlations \(q_\omega(0, x)\) (\(\abs{x}_1 \ge 2\)) directly from the nearest-neighbor bond energy, we certify lower bounds on linear combinations of local observables using positive semidefinite operators on finite lattice patches, supplemented by two exact local stationarity identities.

First, for any finite neighborhood \((p, E, S)\) and any operator \(F \in \mathrm{Op}(X)\) quiet outside \(S\), set \(D = F - F^\dagger\) (\(D^\dagger = -D\)) and substitute \(A = 0\), \(v = 0\), and \(F_t = D + t\Id\) (\(t \in \R\)) into Proposition~\ref{prop:first-moment}. Using the algebraic identity
\[
  F_t^\dagger H F_t - \frac{1}{2}\bigl(F_t^\dagger F_t H + H F_t^\dagger F_t\bigr)
  = \bigl(D^\dagger H D - \tfrac{1}{2}(D^\dagger D H + H D^\dagger D)\bigr) + t(H D - D H),
\]
nonnegativity of the real expectation for all \(t \in \R\) forces \(\re\omega(H D - D H) = 0\). Since \(H^\dagger = H\) implies \(H D - D H = [H, F] + [H, F]^\dagger\), this yields the exact \emph{local stationarity identity}
\begin{equation}\label{eq:stationary}
  \re\,\omega\bigl([H_E(j, 1),\, F]\bigr) = 0.
\end{equation}
We instantiate~\eqref{eq:stationary} for two three-site pair products (inserted via \(D = F - F^\dagger\)):
\begin{enumerate}
  \item the \emph{bent} probe \(F_{\mathrm{bent}} = T_{0, e_0} P_{0, e_1}\) (whose active neighborhood \(E\) contains \(10\) sites and \(10\) bonds touching \(\{0, e_0, e_1\}\)), and
  \item the \emph{line} probe \(F_{\mathrm{line}} = T_{0, e_0} P_{0, -e_0}\) (whose active neighborhood \(E\) contains \(11\) sites and \(10\) bonds touching \(\{0, e_0, -e_0\}\)).
\end{enumerate}
Expanding the commutators \([H_E(j,1), F_{\mathrm{bent}}]\) and \([H_E(j,1), F_{\mathrm{line}}]\) symbolically in the algebra of \(T\)- and \(P\)-words produces two exact linear relations
\begin{equation}\label{eq:bent-line}
  j\,\mathrm{bent}_T(\omega) - (1+j)\,\mathrm{bent}_P(\omega) = 0,
  \qquad
  j\,\mathrm{line}_T(\omega) - (1+j)\,\mathrm{line}_P(\omega) = 0,
\end{equation}
connecting the two-site observables appearing in \(W\) to three- and four-site words supported on small lattice clusters. Because \(j\) and \(1+j\) are linear in \(s = 21/1000 - \eta\), multiplying~\eqref{eq:bent-line} by fixed rational Lagrange multipliers and adding them to \(S(W) - B(u, w)\) defines two coupling-independent local functionals \(L_0(\omega)\) and \(L_1(\omega)\) (explicitly, the integer linear combinations \code{mainRow} and \code{changeRow} of \code{Nematic/Charges.lean} evaluated on \(\omega\) and divided by the common scale \(D_{\mathrm{sc}} = 6\cdot 10^{13}\)) satisfying, for every \(D_4\)-symmetric \(\omega \in \Min(j, 1)\),
\begin{equation}\label{eq:margin-split}
  S(W) - B(u, w)
  = c_0 + L_0(\omega) + s\bigl(c_1 + L_1(\omega)\bigr)
    + \frac{761}{1000}\,D_\eta(\omega) + \frac{117}{125}\,s\,D_0(\omega),
\end{equation}
where \(c_0 = 757802293421301 / 10^{15}\) and \(c_1 = 13121619669521 / (15\cdot 10^{12})\).

Next, we certify lower bounds on \(L_0(\omega)\) and \(L_1(\omega)\) by decomposing them into five local Hermitian operators \(O_\alpha\) supported on small lattice patches \(\Lambda_\alpha \subset \Z^2\) (three 9-site patches for \(L_0\) and two 6-site patches for \(L_1\); see Figure~\ref{fig:certificates}, right, and Table~\ref{tab:patches}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
  \begin{scope}[shift={(0.0, 0.0)}]
    \node[font=\footnotesize\bfseries, text=linknavy, anchor=north west, inner sep=0pt]
      at (0.0, 5.45) {(a) Width-\(3\) strip and seam gates};

    \fill[selfill, rounded corners=3pt] (0.55, 0.50) rectangle (5.65, 2.22);
    \fill[selfill, rounded corners=3pt] (0.55, 2.98) rectangle (5.65, 4.70);

    \node[font=\fontsize{6.6pt}{7.6pt}\selectfont, text=selink, anchor=west]
      at (0.55, 4.90) {Strip \(k+1\) (FCS, \(\dim\mathrm{Aux}=11\))};
    \node[font=\fontsize{6.6pt}{7.6pt}\selectfont, text=selink, anchor=west]
      at (0.55, 0.24) {Strip \(k\) (FCS, \(\dim\mathrm{Aux}=11\))};

    \foreach \y in {0.80, 1.36, 1.92, 3.28, 3.84, 4.40} {
      \draw[subgray!40, line width=0.6pt] (0.78, \y) -- (5.42, \y);
    }
    \foreach \x in {1.15, 2.10, 3.05, 4.00, 4.95} {
      \draw[subgray!40, line width=0.6pt] (\x, 0.80) -- (\x, 1.92);
      \draw[subgray!40, line width=0.6pt] (\x, 3.28) -- (\x, 4.40);
      \draw[gateink, line width=1.05pt] (\x, 1.92) -- (\x, 3.28);
      \fill[gatefill, draw=gateink, line width=0.75pt, rounded corners=2.5pt]
        (\x-0.23, 2.34) rectangle (\x+0.23, 2.86);
      \node[font=\scriptsize\bfseries, text=gateink] at (\x, 2.60) {\(G\)};
    }

    \foreach \x in {1.15, 2.10, 3.05, 4.00, 4.95} {
      \foreach \y in {0.80, 1.36, 1.92, 3.28, 3.84, 4.40} {
        \fill[selink] (\x, \y) circle (2.1pt);
      }
    }

    \node[font=\fontsize{6.0pt}{7pt}\selectfont, text=subgray, anchor=east] at (0.52, 0.80) {row 0};
    \node[font=\fontsize{6.0pt}{7pt}\selectfont, text=subgray, anchor=east] at (0.52, 1.36) {row 1};
    \node[font=\fontsize{6.0pt}{7pt}\selectfont, text=subgray, anchor=east] at (0.52, 1.92) {row 2};
    \node[font=\fontsize{6.0pt}{7pt}\selectfont, text=subgray, anchor=east] at (0.52, 3.28) {row 0};
    \node[font=\fontsize{6.0pt}{7pt}\selectfont, text=subgray, anchor=east] at (0.52, 3.84) {row 1};
    \node[font=\fontsize{6.0pt}{7pt}\selectfont, text=subgray, anchor=east] at (0.52, 4.40) {row 2};

    \draw[dashed, subgray!65, rounded corners=2pt] (4.70, 0.62) rectangle (5.20, 2.10);
    \node[font=\fontsize{5.8pt}{6.8pt}\selectfont, text=subgray, anchor=west]
      at (5.25, 1.36) {\(27\)};
  \end{scope}

  \draw[subgray!25, line width=0.5pt] (6.12, 0.15) -- (6.12, 5.42);

  \begin{scope}[shift={(6.45, 0.0)}]
    \node[font=\footnotesize\bfseries, text=linknavy, anchor=north west, inner sep=0pt]
      at (0.0, 5.45) {(b) Five certified Gram patches (\(L_0\) top, \(L_1\) bottom)};

    \begin{scope}[shift={(0.25, 3.45)}, scale=0.55]
      \draw[subgray!20, step=1] (0,0) grid (4,2);
      \draw[selink, line width=1.05pt]
        (0,1)--(4,1) (2,0)--(3,0) (2,2)--(3,2) (2,0)--(2,2) (3,0)--(3,2);
      \foreach \x/\y in {2/0,3/0,0/1,1/1,2/1,3/1,4/1,2/2,3/2} {
        \fill[selink] (\x,\y) circle (4.2pt);
      }
      \node[font=\fontsize{6.6pt}{7.8pt}\selectfont, align=center, anchor=north]
        at (2, -0.30) {\textbf{Tail}\\9 sites, \(m{=}858\)};
    \end{scope}

    \begin{scope}[shift={(3.75, 3.45)}, scale=0.55]
      \draw[subgray!20, step=1] (0,0) grid (2,2);
      \draw[selink, line width=1.05pt]
        (0,0)--(2,0) (0,1)--(2,1) (0,2)--(2,2)
        (0,0)--(0,2) (1,0)--(1,2) (2,0)--(2,2);
      \foreach \x in {0,1,2} {
        \foreach \y in {0,1,2} {
          \fill[selink] (\x,\y) circle (4.2pt);
        }
      }
      \node[font=\fontsize{6.6pt}{7.8pt}\selectfont, align=center, anchor=north]
        at (1, -0.30) {\textbf{Square}\\9 sites, \(m{=}433\)};
    \end{scope}

    \begin{scope}[shift={(6.20, 3.45)}, scale=0.55]
      \draw[subgray!20, step=1] (0,0) grid (4,2);
      \draw[selink, line width=1.05pt]
        (0,1)--(4,1) (1,0)--(1,2) (3,0)--(3,2);
      \foreach \x/\y in {1/0,3/0,0/1,1/1,2/1,3/1,4/1,1/2,3/2} {
        \fill[selink] (\x,\y) circle (4.2pt);
      }
      \node[font=\fontsize{6.6pt}{7.8pt}\selectfont, align=center, anchor=north]
        at (2, -0.30) {\textbf{Fork}\\9 sites, \(m{=}454\)};
    \end{scope}

    \begin{scope}[shift={(1.75, 1.15)}, scale=0.60]
      \draw[subgray!20, step=1] (0,0) grid (2,1);
      \draw[nemink, line width=1.05pt]
        (0,0)--(2,0) (0,1)--(2,1) (0,0)--(0,1) (1,0)--(1,1) (2,0)--(2,1);
      \foreach \x in {0,1,2} {
        \foreach \y in {0,1} {
          \fill[nemink] (\x,\y) circle (4.2pt);
        }
      }
      \node[font=\fontsize{6.6pt}{7.8pt}\selectfont, align=center, anchor=north]
        at (1, -0.30) {\textbf{Rect}\\6 sites, \(m{=}29\)};
    \end{scope}

    \begin{scope}[shift={(5.25, 0.85)}, scale=0.60]
      \draw[subgray!20, step=1] (0,0) grid (3,2);
      \draw[nemink, line width=1.05pt]
        (0,1)--(3,1) (1,0)--(1,2);
      \foreach \x/\y in {1/0,0/1,1/1,2/1,3/1,1/2} {
        \fill[nemink] (\x,\y) circle (4.2pt);
      }
      \node[font=\fontsize{6.6pt}{7.8pt}\selectfont, align=center, anchor=north]
        at (1.5, -0.30) {\textbf{Star}\\6 sites, \(m{=}46\)};
    \end{scope}
  \end{scope}
\end{tikzpicture}
\caption{Geometric ingredients of the certified lower bound. (a) Width-\(3\) finitely correlated strip states with a completely positive reset term (\(27\) column states, auxiliary dimension \(11\)) coupled across horizontal seams by disjoint real orthogonal two-site gates \(G\) acting on \(\mathrm{span}\{\lvert 00\rangle,\lvert 11\rangle,\lvert 22\rangle\}\). (b) The five lattice patches used in the exact integer Gram decomposition: three \(9\)-site patches (\code{Tail}, \code{Square}, \code{Fork}) certifying \(L_0\), and two \(6\)-site patches (\code{Rect}, \code{Star}) certifying \(L_1\), with orbit counts \(m\) in the zero-magnetization sector.}
\label{fig:certificates}
\end{figure}

Each patch operator \(O_\alpha\) is built as a finite integer sum of \(SO(3)\)-invariant spin words (products of \(T\) and \(P\) atoms), symmetrized under Hermitian conjugation and the patch's spatial reflections (yielding a multiplicity factor \(f_\alpha \in \{4, 8, 16\}\); for \code{Square}, diagonal axis exchange is included in this operator symmetrization), so that with \(I_0 = \{\code{Tail}, \code{Square}, \code{Fork}\}\) and \(I_1 = \{\code{Rect}, \code{Star}\}\),
\[
  L_r(\omega) = \sum_{\alpha \in I_r} \frac{\re\,\omega(O_\alpha)}{f_\alpha D_{\mathrm{sc}}}
  \qquad (r \in \{0, 1\})
\]
for every \(D_4\)-symmetric \(\omega \in \TI\).

Because every \(O_\alpha\) is Hermitian and commutes with global \(SO(3)\) spin rotations, applying spin raising and lowering operators preserves every eigenvalue and carries any nonzero eigenvector of \(O_\alpha\) to a nonzero eigenvector in the zero-magnetization sector \(S_{\mathrm{tot}}^z = 0\). Moreover, \(O_\alpha\) commutes with spin reversal and with the patch's \(1\) or \(2\) commuting spatial reflections, decomposing the zero-magnetization sector into \(h_\alpha \in \{4, 8\}\) sign sectors whose configurations organize into \(m_\alpha\) symmetry orbits (\(m_\alpha \le 858\) for \(9\) sites and \(m_\alpha \le 46\) for \(6\) sites, with rows and columns forced to zero whenever a sign character is incompatible with a configuration's stabilizer). On each sector page \(q < h_\alpha\), let \(A_q\) be the orbit-representative action matrix with incompatible rows and columns zeroed, and let \(a_i \in \{1,\dots,8\}\) be the positive integer orbit weight of representative \(i\). Positivity of the shifted weighted symmetric matrix \(C_{ij} = a_i\bigl((A_q)_{ij} + \sigma_\alpha \delta_{ij}\bigr)\) is verified in the Lean kernel using an exact integer Gram matrix \(V_q^{\mathsf T} V_q\) with entrywise residual margin \(\tau_\alpha\):
\[
  \bigl|C_{ij} - (V_q^{\mathsf T} V_q)_{ij} - m_\alpha \tau_\alpha \delta_{ij}\bigr|
  \le \tau_\alpha
  \qquad (1 \le i, j \le m_\alpha).
\]
Completing pairs \(\abs{x_i x_j} \le (x_i^2 + x_j^2)/2\) shows that the diagonal reserve \(m_\alpha \tau_\alpha \Id\) absorbs every rounding residual unconditionally, certifying \(C \succeq 0\). Every nonzero sampled eigenvector \(z\) of \(O_\alpha + \sigma_\alpha \Id\) in sector \(q\) satisfies \(C z = \lambda\,\diag(a_i)\,z\), forcing \(\lambda \ge 0\); hence \(O_\alpha + \sigma_\alpha \Id \succeq 0\) on the full patch Hilbert space \((\C^3)^{\otimes \abs{\Lambda_\alpha}}\), and therefore
\[
  -\frac{\sigma_\alpha}{f_\alpha D_{\mathrm{sc}}} \le \frac{\re\,\omega(O_\alpha)}{f_\alpha D_{\mathrm{sc}}}.
\]
The parameters and exact lower bounds of all five patches are listed in Table~\ref{tab:patches}. Summing the three patches for \(L_0\) and the two patches for \(L_1\) gives
\begin{equation}\label{eq:L0-L1}
  L_0(\omega) \ge -\frac{757400}{10^6},
  \qquad
  L_1(\omega) \ge -\frac{883200}{10^6}.
\end{equation}

\begin{table}[ht]
\centering
\caption{Parameters and exact certified lower bounds for the five Gram patches (\(D_{\mathrm{sc}} = 6\cdot 10^{13}\)).}
\label{tab:patches}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Patch & Role & Sites & \(m_\alpha\) & \(h_\alpha\) & \(f_\alpha\) & Shift \(\sigma_\alpha\) & Lower bound \(-\sigma_\alpha/(f_\alpha D_{\mathrm{sc}})\) \\
\midrule
\code{Tail}   & \(L_0\) & \(9\) & \(858\) & \(4\) & \(4\)  & \(127{,}629{,}600{,}000{,}000\) & \(-531790/10^6\) \\
\code{Square} & \(L_0\) & \(9\) & \(433\) & \(8\) & \(16\) &  \(30{,}361{,}920{,}000{,}000\) &  \(-31627/10^6\) \\
\code{Fork}   & \(L_0\) & \(9\) & \(454\) & \(8\) & \(8\)  &  \(93{,}111{,}840{,}000{,}000\) & \(-193983/10^6\) \\
\midrule
Subtotal \(L_0\) & & & & & & & \(-757400/10^6\) \\
\midrule
\code{Rect}   & \(L_1\) & \(6\) &  \(29\) & \(8\) & \(8\)  & \(213{,}280{,}800{,}000{,}000\) & \(-444335/10^6\) \\
\code{Star}   & \(L_1\) & \(6\) &  \(46\) & \(4\) & \(4\)  & \(105{,}327{,}600{,}000{,}000\) & \(-438865/10^6\) \\
\midrule
Subtotal \(L_1\) & & & & & & & \(-883200/10^6\) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Coupling interpolation and proof of Theorem~\ref{thm:nematic}}

We now complete the proof of Theorem~\ref{thm:nematic}.

\begin{proof}[Proof of Theorem~\ref{thm:nematic}]
Assume \(K > 0\) and \(-1/2 \le J/K \le -979/2000\). By Theorem~\ref{thm:periodic-bragg}(1), every \(\omega \in \Bulk(J,K)\) lies in \(\Min(J,K)\), so it suffices to consider an arbitrary \(\omega \in \Min(J,K)\). Rescaling by \(K > 0\) and passing to the \(D_4\)-symmetrized minimizer \(\nu \in \Min(j, 1)\) preserves \(\btens(\nu) = \btens(\omega)\).

By Proposition~\ref{prop:strip}, \(D_\eta(\nu) \ge 0\). Furthermore, since \(j \le -979/2000 < 0\),~\eqref{eq:uw-nonneg} gives \(d \le c\). We claim that these two inequalities imply \(D_0(\nu) \ge -\frac{3}{10}\eta\): indeed, if \(D_0(\nu) \ge 0\) this is immediate since \(\eta \ge 0\); otherwise \(5c < 7594835284/10^{10}\), so \(d \le c\) implies
\[
  3d - \frac{1754673210}{10^{10}}
  \le \frac{3}{5}\cdot\frac{7594835284}{10^{10}} - \frac{1754673210}{10^{10}}
  < \frac{3}{10},
\]
and therefore \(D_0(\nu) = D_\eta(\nu) - \eta(3d - 1754673210/10^{10}) \ge -\frac{3}{10}\eta\).

Now substitute \(D_\eta(\nu) \ge 0\), \(D_0(\nu) \ge -\frac{3}{10}\eta\), and~\eqref{eq:L0-L1} into~\eqref{eq:margin-split}. Since \(s \in [0, 21/1000]\) and \(\eta \in [0, 21/1000]\) satisfy \(s + \eta = 21/1000\), we have
\[
  c_1 - \frac{883200}{10^6} = -\frac{126380330479}{15\cdot 10^{12}} > -\frac{85}{10000},
  \qquad
  \frac{117}{125}\,s\,\left(\frac{3}{10}\right) \le \frac{117}{125}\cdot\frac{21}{1000}\cdot\frac{3}{10} < \frac{85}{10000}.
\]
Consequently,
\begin{align*}
  S(W) - B(u, w)
  &\ge c_0 - \frac{757400}{10^6} - \frac{85}{10000}\,s - \frac{85}{10000}\,\eta \\
  &= \frac{757802293421301}{10^{15}} - \frac{757400}{10^6} - \frac{85}{10000}\cdot\frac{21}{1000} \\
  &= \frac{223793421301}{10^{15}} > \frac{1}{5000}.
\end{align*}
Combining this strict margin with Proposition~\ref{prop:budget} and Proposition~\ref{prop:zero-mode} yields
\[
  \btens(\omega) = \btens(\nu) \ge 20\bigl(S(W) - B(u, w)\bigr) \ge \frac{20}{5000} = \frac{1}{250}.
\]

Finally, because \([-1/2, -979/2000] \subset (-1, 0)\), Theorem~\ref{thm:selection}(2) gives all four remote selection properties (\(\mathrm{Uniaxial}(\mathrm{remote}_U(\omega))\), \(\mathrm{AxialSpectrum}(\mathrm{remote}_U(\omega))\), \(\mathrm{WeakAxes}(\omega)\), and \(\mathrm{NoDipole}(\omega)\), in particular \(\omega(S_x^a S_y^b) \to 0\) as \(y \to \infty\)) for every \(\omega \in \Bulk(J,K) \cup \Min(J,K)\). Nonemptiness of \(\Bulk(J,K)\) and \(\Min(J,K)\) follows from Proposition~\ref{prop:model-existence}(2), and for the fixed infinite-volume state \(\omega\) the square-window limit \(I_\omega(B_{m_L}) \to \btens(\omega)\) follows from Theorem~\ref{thm:periodic-bragg}(2), completing the proof of Theorem~\ref{thm:nematic}.
\end{proof}

%% file: discussion.tex
\section{Discussion and Open Problems}\label{sec:discussion}

Theorem~\ref{thm:nematic} establishes that the single-layer two-dimensional spin-\(1\) bilinear--biquadratic model hosts a genuine zero-temperature quantum spin-nematic phase on \(-1/2 \le J/K \le -979/2000\): in every even periodic ground-state limit and every translation-invariant energy-density minimizer, uniform quadrupolar long-range order \(\btens(\omega) \ge 1/250 > 0\) coexists with large-distance vanishing of dipolar spin correlations \(\lim_{x\to\mathcal F_{\mathrm{cof}}} \omega(D S_x^a F) = 0\) in the same infinite-volume state. At the same time, Theorem~\ref{thm:selection} shows that dipole vanishing and uniaxial remote selection hold without any reflection-positivity restriction across the entire open ferroquadrupolar window \(-1 < J/K < 0\), on arbitrary connected infinite graphs of uniformly bounded degree as well as for all translation-invariant energy-density minimizers on \(\Z^2\).

On a uniaxial component with \(p>0\), the remote matrix \(R_{p,n}=(1-p)\Id/3+p\,nn^{\mathsf T}\) gives \(\Tr(R_{p,n} Q^{ab})=-2p(n_a n_b-\frac{1}{3}\delta_{ab})\). Thus spin fluctuations are suppressed along the director and enhanced in the perpendicular plane, matching the planar-fluctuation sign of the ferroquadrupolar phase~\cite{papanicolaou1988,harada2002} and its random-loop description by Ueltschi~\cite{ueltschi2015}. On the simple cubic lattice, Caci et al.~\cite{caci2023} compared the corresponding Poisson--Dirichlet prediction for the order-parameter distribution with quantum Monte Carlo simulations. Here the sign follows from the matrix-unit inequalities in Section~\ref{sec:selection} without any hypothesis on loop lengths.

Several physically and mathematically natural questions lie beyond the eight formally verified statements of this paper:
\begin{enumerate}
  \item \emph{Extending certified quadrupolar order across \((-979/2000, 0)\) and \((-1, -1/2)\).} On \(-979/2000 < J/K < 0\), both bond-centered reflection positivity (Section~\ref{sec:infrared}) and dipole/uniaxial selection (Section~\ref{sec:selection}) already hold. Extending the certified lower bound \(\btens > 0\) farther toward \(J/K = 0\) using larger local positivity windows runs into a sharp combinatorial scaling barrier in the present dense parity-page representation: a \(12\)-site window already has zero-magnetization dimension \(\sum_{k=0}^6 \binom{12}{2k}\binom{2k}{k} = 73{,}789\) (at least \(9{,}224\) representatives under eight sign choices for three commuting involutions, requiring several gigabytes for the action rows alone before storing Gram factors). On the ferromagnetic side \(-1 < J/K < -1/2\), where \(K + 2J < 0\), bond-centered reflection positivity fails in its current form, so establishing \(\btens > 0\) there requires a new mechanism beyond the Dyson--Lieb--Simon infrared bound.
  \item \emph{Pure-state axis selection and pointwise quadrupolar convergence.} In Theorem~\ref{thm:selection}, the uniaxial family \(\{R_{p,n} : p \in [0,1],\, \norm{n} = 1\}\) allows both \(p = 0\) and statistical mixtures over different axes \(n\). General constructions of symmetry-breaking states by superposing low-lying levels are due to Koma and Tasaki~\cite{koma1994} and Tasaki~\cite{tasaki2019}. For the present model, we expect that Theorem~\ref{thm:nematic} and extremal decomposition will yield pure ground states with a fixed director, \(p>0\), and residual symmetry \(O(2)\subset SO(3)\). This construction and pointwise convergence of \(\tau_\omega(0,x)\) lie beyond the verified theorems.
  \item \emph{Quantitative decay of dipolar correlations and Goldstone excitations.} Theorem~\ref{thm:selection} proves qualitative cofinite decay \(\omega(D S_x^a F) \to 0\) without a quantitative rate. At positive temperature in two dimensions, Benassi, Fr\"ohlich, and Ueltschi~\cite{bfu2017} proved a power-law upper bound on spin correlations. Ueltschi~\cite{ueltschi2013} conjectured exponential decay at every finite inverse temperature for \(0<-J<K\). At \(T=0\), breaking \(SO(3)\) to \(O(2)\) at zero magnetization gives two Goldstone modes by the counting rule of Watanabe and Murayama~\cite{wm2012}, since the commutator of the two broken generators has zero expectation. Matveev's spin-wave calculation~\cite{matveev1974} gives a doubly degenerate linear dispersion. For the square lattice, Pires~\cite{pires2014} predicts a transverse spin structure factor linear in \(\abs{k}\) at small momenta within mean-field theory, suggesting algebraic decay in real space. The dispersion and sharp decay rate remain to be proved.
  \item \emph{Behavior at the \(SU(3)\) endpoints \(J/K = -1\) and \(J/K = 0\).} At \(J/K = -1\) (where \(K + J = 0\)), the Hamiltonian becomes the \(SU(3)\) ferromagnet \(-K\sum_{\langle i,j\rangle}(\Id + T_{ij})\), which has degenerate ferromagnetic ground states with nonvanishing dipolar order. At the purely biquadratic point \(J/K = 0\) (where \(-J = 0\)), the Hamiltonian \(-K\sum_{\langle i,j\rangle}(\Id + P_{ij})\) has enhanced bipartite \(SU(3)\) symmetry. Up to an additive constant and a positive energy scale, this is the \(N=3\) antiferromagnet with fundamental and conjugate representations on opposite sublattices. Square-lattice quantum Monte Carlo simulations find evidence of N\'eel order at this endpoint~\cite{harada2001,hkt2003}. Neither endpoint is covered by Theorem~\ref{thm:selection}.
\end{enumerate}

%% file: verification.tex
\section{Formal Verification in Lean 4}\label{app:verification}

All eight public theorems underlying Proposition~\ref{prop:model-existence} and Theorems~\ref{thm:periodic-bragg}--\ref{thm:nematic} have been formalized and mechanically verified from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the accompanying standalone Lake package \code{spin1-nematic-lean} (distributed under the Apache-2.0 license, publicly available at \url{https://github.com/takkyu2/spin1-nematic-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25564888}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point calculation, external numerical solver, or external data file enters the formal verification. Offline numerical optimization was used only to search for the Fourier filter, strip tensor, and integer Gram candidates; every coefficient entering the proofs is stored as an exact Lean integer and verified inside the Lean kernel.

\subsection{Architecture and declaration concordance}\label{subsec:concordance}

The standalone specification file \code{Challenge.lean} (299 physical lines, 13,821 bytes) imports only \code{Mathlib}, states all model definitions in the \code{Nematic} namespace, and places one intentional \code{by sorry} slot at each of the eight public comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (68 lines) imports no part of \code{Challenge.lean}; it starts from an independent verbatim copy of the model definitions in \code{Nematic/Model.lean} and proves all eight targets across 279 mathematical and certificate modules under \code{Nematic/}. Across the package there are 283 Lean source files (each beginning with a \code{module} header), totaling 67,129 physical lines and 112,464,073 bytes (with the longest file, \code{Nematic/DataTailPage3.lean}, at 1,894 lines), within a 306-file standalone repository totaling 112,680,079 bytes (107.46~MiB, excluding \code{.git} and \code{.lake}).

Table~\ref{tab:concordance} matches the eight comparison targets in \code{Challenge.lean} and \code{Solution.lean} with the statements in this paper.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the eight verified targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{Nematic}) and the statements in this paper.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript statement & Lean target (\code{Nematic.*}) & Primary implementation modules\\
\midrule
Proposition~\ref{prop:model-existence}(1) & \code{model_faithfulness} & \code{Model}, \code{Local}, \code{Algebra}, \code{Torus}\\
Proposition~\ref{prop:model-existence}(2) & \code{nonvacuity} & \code{Ground}, \code{Torus}, \code{Thermodynamics}\\
Proposition~\ref{prop:model-existence}(3) & \code{graph_nonvacuity} & \code{Exhaust}\\
Theorem~\ref{thm:periodic-bragg}(1) & \code{periodic} & \code{Panel}, \code{Thermodynamics}, \code{Perron}\\
Theorem~\ref{thm:periodic-bragg}(2) & \code{bragg_intensity} & \code{Kernel}, \code{Bragg}\\
Theorem~\ref{thm:selection}(1) & \code{graph_selection} & \code{Comparison}--\code{Rotation}, \code{Remote}--\code{Factor}, \code{Orientation}--\code{Form}, \code{Cancellation}--\code{Condition}, \code{Axis}--\code{Values}, \code{LocalProbe}--\code{Claims}\\
Theorem~\ref{thm:selection}(2) & \code{density_selection} & \code{Positive}--\code{Selected}, \code{Packing}--\code{Density}, \code{Perron}\\
Theorem~\ref{thm:nematic} & \code{quantum_nematic} & \code{CompletionC}--\code{Infrared}, \code{Harmonic}--\code{FilterBound}, \code{Blocks}--\code{Witness}, \code{Products}--\code{Interval}, \code{Angular}--\code{FastRows}, \code{Patch*}--\code{Bound*}, \code{Collect}, \code{Order}, \code{Solution}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Archived local verification record}\label{subsec:verif-record}

As recorded in \code{docs/Verification.md} of the accompanying package, local mechanical verification was performed on Apple M4 macOS~27.2.1 (arm64, 10 logical CPUs, 24~GiB RAM, single-threaded Lean workers, \code{VERIFY_JOBS=2}) in two sequential stages:
\begin{enumerate}
  \item \emph{Single-pass clean build, interface check, and axiom audit (\code{scripts/verify.sh}):} validated package metadata, pinned dependency checkouts, \code{module} headers, file-size and line-count limits, prohibited tokens, and import-graph acyclicity (\code{scripts/check.py}); compiled all 281 project modules once into an empty output directory (longest chain 83 modules; 2,355.26~s wall time, exit~0, peak single-process RSS 5,931,204,608 bytes); audited all 13,060 local kernel declarations in \code{Solution} (including 10,854 theorems and 2,082 definitions) and all 97 non-placeholder declarations in \code{Challenge} across separate Lake environments via \code{scripts/Interface.lean}; and verified both \code{Axioms.lean} and an independently restated namespace \code{Restated} (sharing \code{Box} and proving \code{remote} agreement by list induction). All eight public targets and all eight restated targets depend exclusively on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}, with zero \code{sorry} in any solution module.
  \item \emph{Dual-kernel comparator replay (\code{scripts/compare.sh}):} verified input and compiled artifact digests, exported \code{Challenge.ndjson} (63,710,159 bytes) and \code{Solution.ndjson} (514,440,315 bytes) via \code{leanexport}, and invoked \code{lake comparator} with a temporary config enabling \texttt{con-ron -\/-jobs=2 -\/-verified} (the committed \code{comparator.json} omits \code{external_kernels}) followed by Lean's default kernel (6,650.01~s total wall time, with \code{con-ron} accepting all 57,078 exported declarations in approximately 3,284.38~s and Lean's default kernel in approximately 2,928.22~s; exit~0, peak single-process RSS 4,314,677,248 bytes).
\end{enumerate}
The recorded SHA-256 digests of the 283 Lean source files and of the 294 verification inputs (283 Lean files plus 11 support, metadata, workflow, and check-script files) are, respectively,
\[
\begin{gathered}
  \text{\small\code{1abab0a37d60b0a0bb3f369807c2d7d6e08172a51035e478ef04e8832bc946d3}},\\
  \text{\small\code{7c5d4904541ece07ad6b6bb1f1ad639c37744db0d77ad476badd03ab44064c73}}.
\end{gathered}
\]
Across the 32 Gram parity pages, Lean certifies 6,108,688 action entries (3,059,816 lower-triangular pairs with symmetry verified in the same predicate) partitioned into 1,576 sub-blocks of at most 48 rows per side, together with 1,106 batched parity-row reconstructions across 15 assembly modules covering all 1,820 orbit representatives.

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The record above reports local self-assessment on macOS rather than hosted Linux registry execution or independent peer review. As with any human-readable manuscript accompanying a formalization, the English mathematical exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.